\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathrsfs}
\usepackage{booktabs,array,tabularx,multirow}
\usepackage[amsmath,thmmarks,framed]{ntheorem}
\usepackage{graphicx,xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning,backgrounds,shapes.geometric,decorations.pathreplacing}
\usepackage{fancyhdr,needspace,placeins}
\usepackage{microtype}
\usepackage[ruled,vlined,linesnumbered]{algorithm2e}
\usepackage{authblk}

\usepackage[numbers,square,comma,sort&compress]{natbib}
\usepackage[hyphens]{url}
\usepackage{tcolorbox}
\tcbuselibrary{skins,breakable}

\definecolor{Ink}{HTML}{192F42}
\definecolor{Accent}{HTML}{285F64}
\definecolor{Copper}{HTML}{9F4923}
\definecolor{Rule}{HTML}{B6C8CB}
\newcommand{\PaperKeywords}{graph isomorphism, canonical labeling, random graphs, smoothed analysis}
\usepackage[colorlinks=true,linkcolor=Accent,citecolor=Accent,urlcolor=Accent,
  linktoc=all,bookmarksnumbered=true,bookmarksdepth=2]{hyperref}
\hypersetup{pdftitle={Linear Expected Time for Graph Isomorphism under Independent Edge Sampling},
  pdfsubject={Canonical labeling and comparison for graphs with independent edges},
  pdfkeywords={\PaperKeywords}}
\usepackage{bookmark}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}

\numberwithin{equation}{section}
\newtheorem{maintheorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]

\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\theorembodyfont{\normalfont}
\newtheorem{definition}[lemma]{Definition}

\newenvironment{proof}[1][Proof]{\par\medskip\noindent\textit{#1.}\ }{\unskip\nobreak\hfill\enskip\mbox{$\square$}\par\medskip}

\newcommand{\Le}{\leqslant}
\newcommand{\Ge}{\geqslant}
\DontPrintSemicolon
\SetAlgoCaptionSeparator{.}
\SetAlCapFnt{\small\color{Ink}}
\SetAlCapNameFnt{\small\color{Ink}}
\SetAlCapNameSty{textbf}
\SetAlFnt{\small}
\SetNlSty{textnormal}{\color{Accent}}{}
\SetArgSty{textnormal}
\SetFuncSty{textsc}
\SetFuncArgSty{textnormal}
\SetKwProg{Fn}{function}{}{}
\SetKw{KwReject}{reject}
\SetKw{KwOutput}{output}
\SetKw{KwContinue}{continue}
\SetKw{KwBreak}{break}
\SetKw{KwTrue}{true}
\SetKwFunction{FOrder}{Order}
\SetKwFunction{FCompare}{Compare}
\SetKwFunction{FCheck}{Check}
\SetKwFunction{FEdges}{SortedEdges}
\SetKwFunction{FKernel}{Kernel}
\SetKwFunction{FMessages}{Messages}
\SetKwFunction{FSelect}{Name}
\SetKwFunction{FBatch}{Batches}
\SetKwFunction{FSend}{Send}
\SetKwFunction{FThin}{Thin}
\SetKwFunction{FCut}{Cut}
\SetKwFunction{FOrderSmall}{OrderSmall}
\SetKwFunction{FPrefix}{Prefix}
\SetKwFunction{FFinish}{Finish}
\SetKwFunction{FExact}{Exact}
\SetKwFunction{FEnqueue}{Enqueue}
\SetKwFunction{FDequeue}{Dequeue}
\SetKwFunction{FRefine}{Refine}

\title{Linear Expected Time for\\Graph Isomorphism under\\Independent Edge Sampling}
\author{Xuda Ye}
\affil{Department of Mathematics, Purdue University}
\hypersetup{pdfauthor={Xuda Ye}}
\date{December 21, 2026}

\begin{document}
\linespread{1.065}\selectfont
\thispagestyle{empty}
\maketitle
\pagestyle{fancy}

\section{Two models for graph isomorphism}\label{sec:intro}

How quickly can we compare a random graph $G$ with any $H$, even a
relabeling of $G$? Our expected time matches the expected output length
in words up to a constant factor. We first treat a common edge probability,
then two probabilities prescribed by a fixed graph.

\subsection{The two theorems}

The inputs are simple undirected graphs on $[n]=\{0,\ldots,n-1\}$.
An isomorphism is a permutation preserving adjacency and nonadjacency.
A canonical labeling numbers the vertices by $[n]$ so that isomorphic
graphs give the same sorted edge list. The numbering need not be unique.

Each input gives $n$ and either an unordered edge list or neighbor
lists in vertex order, with arbitrary order within each list. Lengths
or end markers delimit the lists. We assume valid inputs. We charge
for reading the raw lists, all preprocessing and writing one image per
vertex and one record per edge. We may stop reading $H$ on rejection.

We use a deterministic \emph{word RAM} with $O(\log(n+2))$ bits per
word, enough for polynomially bounded indices. Each word access,
comparison or elementary arithmetic operation on indices costs one step.
General canonization may also use a sequential work tape at bit cost.
Logarithms have base two unless written $\ln$.

Write $T(G,H)$ for the maximum running time over numberings and list
orders of the two graphs. The supremum over $H$ ranges over all simple
graphs on $[n]$. Under $\mathcal G(n,p)$ each pair is an edge
independently with probability $p$.

\begin{maintheorem}[Binomial random graphs]\label{thm:main}
Given only $G,H$, a deterministic word RAM algorithm always returns a
canonical copy of $G$ and its labeling. It gives an isomorphism $G\to H$
or reports that none exists. For an absolute constant
$C$, all $n\Ge1$ and all $p\in[0,1]$,
\begin{equation*}
  \begin{aligned}
    \mathbb E_{G\sim\mathcal G(n,p)}\biggl[\sup_H T(G,H)\biggr]
        &\Le C(n+pn^2),\\
    \Pr\nolimits_{G\sim\mathcal G(n,p)}
       \biggl[\sup_H T(G,H)>C(n+pn^2)\biggr]
        &\Le \exp\bigl(-(\log n)^4\bigr).
  \end{aligned}
\end{equation*}
\end{maintheorem}

For a fixed graph $F$ on $[n]$, under $\mathcal G_F(p)$ include each
pair $e$ independently with probability $p_e$. The edge probabilities
and the mean $\mu$ of $m=|E(G)|$ are
\begin{equation}\label{eq:template}
        p_e=\begin{cases}
           p & e\in E(F),\\
           1-p & e\notin E(F),
        \end{cases}
        \qquad
        \mu=p|E(F)|+(1-p)|E(\overline F)|.
\end{equation}
Thus $\mathcal G(n,p)=\mathcal G_{K_n}(p)$ and
$\mathcal G_F(p)=\mathcal G_{\overline F}(1-p)$.

\begin{maintheorem}[Two edge probabilities]\label{thm:template}
For absolute constants $C,D$, every graph $F$ on $[n]$ and
$D/n\Le p\Le 1-D/n$, the same algorithm satisfies
\begin{equation*}
  \begin{aligned}
    \mathbb E_{G\sim\mathcal G_F(p)}\biggl[\sup_H T(G,H)\biggr]
      &\Le C(n+\mu),\\
    \Pr\nolimits_{G\sim\mathcal G_F(p)}
      \biggl[\sup_H T(G,H)>C(n+\mu)\biggr]
      &\Le \exp\bigl(-(\log n)^4\bigr).
  \end{aligned}
\end{equation*}
More generally, both inequalities hold when the pairs $e$ are present
independently with individual probabilities $p_e\in[D/n,1-D/n]$,
using their joint law and $\mu=\sum_e p_e$.
\end{maintheorem}

Neither $p$ nor $F$ is supplied to the algorithm. In both theorems the
budget is linear in the number of vertices plus the expected number of
edges. Indeed for $\mathcal G(n,p)$,
\begin{equation*}
             n+\mathbb E_{G\sim\mathcal G(n,p)}\bigl[m\bigr]
               = n+p\binom n2=\Theta(n+pn^2).
\end{equation*}
Writing the labeling and edge list takes $\Omega(n+m)$ word operations,
so both expected bounds are optimal for these outputs. The probability
bounds also hold with $C(n+m)$, the budget for the observed size,
by Proposition~\ref{prop:excess}. Corollary~\ref{cor:fixed} treats
sampling a fixed number of pairs.

For $p\sim c/n$ with any fixed $c>0$, Theorem~\ref{thm:main} gives
linear expected time in $n$. Even a single decision bit requires this
much time against an arbitrary target, as Section~\ref{sec:lower} shows.
For independently sampled $G,H$, a test can often reject by reading
only the edge counts. Proposition~\ref{prop:independent} in
Appendix~\ref{sec:independent} determines the optimal expectation in
that model. For $p=c/n$ with fixed $c\Ge D$,
Theorem~\ref{thm:template} gives expected time $\Theta_c(n+|E(\overline F)|)$
since $\mu=(1-2p)|E(\overline F)|+p\binom n2$.
At $p=0$ the second model would include every graph as a deterministic
input. We make no such worst-case claim.

\subsection{Earlier bounds for random graphs}

We say an event holds with high probability if its probability tends
to one. A time bound on such an event need not give a bound on the
expectation. Even an exceptional probability smaller than every fixed
inverse power of $n$ may leave a substantial contribution from a
quasipolynomial computation. At $p=1/2$ all labeled graphs have the
same probability. The linear average time of \citet{BK79} in this case
is quadratic in $n$. The simpler algorithm of \citet{BES80} succeeds on
almost all graphs. Table~\ref{tab:previous} places these results alongside
bounds for varying $p$.

\begin{table}[!htb]
  \centering
  \begingroup
\small
\setlength{\tabcolsep}{3.5pt}
\renewcommand{\arraystretch}{1.20}
\begin{tabularx}{\linewidth}{@{}l>{\centering\arraybackslash}p{.277\linewidth}X@{}}
\toprule
\textbf{Source} & \textbf{Edge probability} & \textbf{Time and guarantee}\\
\midrule
Babai and Ku\v{c}era \citep{BK79}
 & \multirow{2}{*}{$p=1/2$} & $O(n^2)$ in expectation\\
Babai, Erd\H{o}s and Selkow \citep{BES80}
 & & $O(n^2)$ whp\\
\midrule
Czajka and Pandurangan \citep{CP08}
 & \multirow{2}{*}{$\displaystyle\frac{np\ln\ln n}{\ln^4 n}\to\infty$}
 & $O(n+m)$ with failure\\
 & & $O(n^{-a})$ for each fixed $a>0$\\
\addlinespace[2pt]
Two rounds$^*$ \citep{JKRS26,CP08}
 & $\displaystyle np\Ge C\frac{\ln^2 n}{(\ln\ln n)^3}$ & $O(n+m)$ whp\\
\addlinespace[3pt]
Three rounds$^*$ \citep{GRS25,CP08}
 & $np\Ge(1+\varepsilon)\ln n$ & $O(n+m)$ whp\\
\midrule
Verbitsky and Zhukovskii \citep{VZ25}
 & $p=O(1/n)$ & $O(n\log n)$ whp\\
\midrule
Verbitsky and Zhukovskii \citep{VZ25}
 & \multirow{3}{*}{All $p\in[0,1]$} & \multirow{2}{*}{Polynomial whp}\\
Anastos, Kwan and Moore \citep{AKM25}
 & & \\
Stable coloring$^*$ \citep{BBG17,AKM25}
 & & $O((n+m)\log n)$ whp\\
\midrule
\multirow{2}{*}{\textbf{Theorem~\ref{thm:main}}}
 & \multirow{2}{*}{All $p\in[0,1]$} & $O(n+pn^2)$ in expectation\\
 & & and with probability $\Ge 1-e^{-(\log n)^4}$\\
\bottomrule
\end{tabularx}
\endgroup

  \caption{Canonical labeling under $\mathcal G(n,p)$. Here whp means
  with high probability. The three rows above the sparse bound take
  $p\Le1/2$, $C$ large and $\varepsilon>0$ fixed. The rows marked
  $*$ combine earlier results.}
  \label{tab:previous}
\end{table}

Comparing neighbor degree multisets takes two rounds of color
refinement. For $p\Le1/2$, \citet[Theorems~2.1, 2.2 and 3.8]{CP08}
give the first such bound in the table. The proof of
\citet[Lemma~18]{JKRS26} gives distinct multisets with high probability
from $np=C\ln^2 n/(\ln\ln n)^3$ up to $p=n^{-9/10}$. For
$np=o(\ln^2 n/(\ln\ln n)^3)$ some rooted neighborhoods of radius two
are isomorphic with high probability \citep[Theorem~1.1]{GRS25},
forcing equal second colors.

For $(1+\varepsilon)\ln n\Le np$ and $p\Le1/2$, the rooted neighborhoods
of radius three are pairwise nonisomorphic with high probability
\citep[Theorem~1.2]{GRS25}. For $p\Le n^{-9/10}$ in this range
the signatures of \citet[Theorem~2.1]{GRS25} use degrees modulo a
fixed integer, counts of these residues among neighbors and multisets
of the count vectors. Three rounds determine them in linear time by
Lemma~\ref{lem:lists}. For $n^{-9/10}<p\Le1/2$ use \citet{CP08}
in both cases.

At lower densities one must also cope with automorphisms. Repeatedly
deleting vertices of degree below two leaves the $2$-core. Its rigidity
for growing $np$ in the sparse range was studied by \citet{LM17}.
Call its vertices of degree at least three \emph{branch vertices}.
For $p\Le1/2$, stable color refinement separates the branch vertices
with high probability \citep[Theorem~7.1]{AKM25}. A canonical stable
coloring takes $O((n+m)\log n)$ time \citep[Theorem~11]{BBG17}.
Once the branch vertices have an order, Section~\ref{sec:kernel} shows
how to restore the remaining vertices in linear time. If separation
fails and at least a quarter of all possible edges are present, one
can afford to try the complement too. For $p>1/2$ this edge count
condition holds with high probability. The tests are invariant and
the complement has parameter $1-p$, giving the stable coloring row.

There is also a range where a linear expectation can be deduced from
earlier estimates. For $np\Le 1+O(n^{-1/3})$, let $s$ be the total
excess, the sum over components of the positive part of the number
of edges minus the number of vertices. In a component with nonempty
core the difference is unchanged by peeling. The sum of the core degrees
minus two per core vertex is $2s$. Thus there are at most $2s$ branch
vertices. One can canonize them together in additional time
$\exp(\log^{O(1)}(s+2))$ by \citet[Theorem~5]{Wiebking20} and the
encoding in Section~\ref{sec:kernel}. Check edge counts and excesses
before making this call on the second graph.

To see the expectation bound choose a fixed $\lambda\Ge1$ exceeding the
upper bound on $n^{1/3}(np-1)$ by at least one. In the random multigraph
model of \citet[Lemma~5]{JKLP93} take $\lceil(n+\lambda n^{2/3})/2\rceil$
edges. With deficiency threshold zero the second estimate there bounds
the probability of excess $r$ by $O(e^{-c r})$ for $r$ above a fixed
constant and some $c>0$. Rounding changes $\lambda$ by $O(n^{-2/3})$.
Given simplicity of the first $i$ edges, the next ordered pair preserves
simplicity with probability $1-1/n-2i/n^2$. The product is bounded away
from zero, so conditioning on simplicity gives the same exponential
tail up to a constant for the uniform simple graph with that many edges.
Couple it to $\mathcal G(n,p)$ by a random edge ordering. Excess is
increasing under edge addition, and the binomial count exceeds the
chosen count with probability $\exp(-\Omega(n^{1/3}))$ or less.
The exponential tail gives bounded expectation for the quasipolynomial
cost in $s$. The last probability absorbs even the cost on all $n$
vertices. This argument does not reach $p\sim c/n$ for fixed $c>1$.

\subsection{Earlier bounds for two edge probabilities}

The law $\mathcal G_F(p)$ also occurs in smoothed analysis. For
$p\Le1/2$ the edges of $\overline F$ have probability $1-p\Ge p$.
The first row of Table~\ref{tab:smoothed} gives the range stated in
\citet[Theorem~1.3]{GRS25}. It assumes that every radius-two
neighborhood in $\overline F$ has at most $n^\lambda$ vertices
for a fixed $0<\lambda<1$.

\begin{table}[!htb]
  \centering
  \begingroup
\small
\setlength{\tabcolsep}{3.5pt}
\renewcommand{\arraystretch}{1.20}
\begin{tabularx}{\linewidth}{@{}l>{\centering\arraybackslash}p{.28\linewidth}X@{}}
\toprule
\textbf{Source} & \textbf{Parameter $p$} & \textbf{Conclusion}\\
\midrule
Gaudio, R\'acz and Sridhar \citep{GRS25}
 & $\displaystyle\frac{np}{\ln^2 n}\to\infty$
 & $O((n+m)\log n)$ labeling\\
Theorem 1.3 & $p\ln^3 n\to0$ & whp for restricted $F$\\
\midrule
Anastos, Kwan and Moore \citep{AKM25}
 & \multirow{2}{*}{$\displaystyle p\Ge\frac{(1+\varepsilon)\ln n}{n}$}
 & All colors distinct whp\\
Theorem 1.2 & & by color refinement\\
\addlinespace[2pt]
Anastos, Kwan and Moore \citep{AKM25}
 & \multirow{2}{*}{$p\Ge100/n$} & Polynomial-time canonical\\
Theorem 1.3 & & labeling whp\\
\midrule
Proposition~\ref{prop:constant}
 & $\displaystyle np\Ge C\frac{\ln^2 n}{(\ln\ln n)^3}$ & Distinct colors in two rounds whp\\
\addlinespace[4pt]
\multirow{2}{*}{\textbf{Theorem~\ref{thm:template}}}
 & \multirow{2}{*}{$D/n\Le p\Le 1-D/n$} & $O(n+\mu)$ in expectation\\
 & & and with probability $\Ge 1-e^{-(\log n)^4}$\\
\bottomrule
\end{tabularx}
\endgroup

  \caption{Independent edge sampling under $\mathcal G_F(p)$. Only the
  first row restricts $\overline F$. Above the last row take $p\Le1/2$
  by symmetry, $C$ large and $\varepsilon>0$ fixed.}
  \label{tab:smoothed}
\end{table}

For any $F$, combining \citet[Theorem~1.2]{AKM25} with the
implementation of \citet{BBG17} gives the first row's time bound
throughout that range.
At $p=100/n$ even $F=K_n$ leaves many isolated vertices. To handle
symmetries, \citet[Theorem~1.3]{AKM25} use two-dimensional
Weisfeiler--Leman refinement, discrepancies from block densities
and exact labeling on small sets.

In Section~1.4 of their paper, \citet{AKM25} discuss near-linear time
for both models and the probability of exceptional inputs. Here the
algorithm always returns the required outputs and the time bound holds
in expectation as well as outside an explicit exceptional event.
Theorem~\ref{thm:template} gives this conclusion for the same order $1/n$
of the smaller probability. Its constant $D$ is large, and the proof gives no
linear time guarantee down to the specific constant $100$ in their
theorem. Nor does it require that color refinement distinguish every
vertex.

\subsection{How the two proofs fit together}

The procedure in Section~\ref{sec:compare} serves both laws.
First try two rounds of color refinement.
Appendix~\ref{sec:constant} extends the two-round bound in
Table~\ref{tab:previous} to independent edges with different probabilities.
Next try to name the branch vertices of the core. In the sparse
homogeneous model, pendant leaves supply random marks. Two messages
arriving along different branches locate a vertex between their sources.
All messages together require only a linear number of operations.
Sections~\ref{sec:kernel} and~\ref{sec:sparse} bound both the work of
finding the sources and the number of branch vertices left to order.

For general $F$ we need a different source of names. Even at $p=c/n$
most vertices can have degree of order $n$. We split by
degree parity twice and use disjoint batches of vertices to send their
colors to neighbors. Sections~\ref{sec:batches} and~\ref{sec:selection}
show that the resulting singleton colors contain, up to a small set,
four independent random samples. The samples appear only in the proof.

Even a small fraction of vertices can be too expensive to canonize
together. Sections~\ref{sec:blocks}--\ref{sec:finish} change dense
blocks by complementation and order small components in phases.
Two snapshots of the colors suffice to control how components join.
We bound the number of vertices and incidences still active after each
phase. This pays both for further refinement and for all the exact
calls. Section~\ref{sec:time} combines the estimates.
Section~\ref{sec:experiments} reports timings for isomorphic pairs
in the homogeneous model.

\clearpage
\section{Lower bounds for sparse graphs}\label{sec:lower}

Is the time for writing the output the only reason for the linear bound
at $p\sim c/n$? Consider a test that returns just the decision bit and
can stop at any time. On two separately stored copies of the same graph
there are many small changes it must rule out. We use a change that
even preserves the degree of each labeled vertex.

Allow random access to the unordered edge arrays or to the neighbor
lists. A probe reads an edge record or a neighbor entry, and one word
operation makes at most a constant number of probes. Give the test
both edge counts, the degrees of all vertices and the list offsets for
free. No other graph-dependent information is supplied.
Neighbor lists may even be sorted individually. An exact test here
and in Appendix~\ref{sec:independent} is deterministic and must answer
correctly on every pair of graphs.
For $p=\Theta(1/n)$ all bounds are uniform for $np$ in any fixed
compact subinterval of $(0,\infty)$.

\begin{proposition}\label{prop:lower}
Let $G\sim\mathcal G(n,p)$ with $p=\Theta(1/n)$. With probability $1-O(1/n)$,
every exact isomorphism test on two separately stored copies of $G$
must probe $\Omega(n)$ entries of the second copy.
\end{proposition}

\begin{lemma}\label{lem:paths}
For $p=\Theta(1/n)$ there is a constant $\eta>0$ such that with
probability $1-O(1/n)$ at least $\eta n$ components of $G\sim\mathcal G(n,p)$
are paths on six vertices.
\end{lemma}

\begin{proof}
For a six-element set $S$ let $X_S$ indicate that $S$ is the vertex
set of such a component, and put $X=\sum_S X_S$. There are $6!/2$
undirected paths on $S$. Each requires five edges, forbids ten more
within $S$ and forbids every edge from $S$ to its complement. Thus
\begin{equation*}
 \mathbb E\bigl[X\bigr]
  =\binom n6\frac{6!}{2}p^5(1-p)^{10+6(n-6)}
  =\Bigl(\frac{(np)^5}{2}e^{-6np}+o(1)\Bigr)n.
\end{equation*}
The coefficient is bounded away from zero. Two distinct overlapping
sets cannot both be components. For disjoint $S,S'$ the only common
conditions exclude the $36$ edges between the sets. Hence
\begin{equation*}
 \mathbb E\bigl[X_S X_{S'}\bigr]
   =(1-p)^{-36}\mathbb E\bigl[X_S\bigr]\,\mathbb E\bigl[X_{S'}\bigr].
\end{equation*}
It follows that
\begin{equation*}
 \operatorname{Var}X
 \Le \mathbb E\bigl[X\bigr]
   +\bigl((1-p)^{-36}-1\bigr)\mathbb E\bigl[X\bigr]^2=O(n).
\end{equation*}
Choose $\eta$ so that $\mathbb E\bigl[X\bigr]\Ge2\eta n$ for large $n$
and apply Chebyshev's inequality.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:lower}]
Suppose the second copy has $t$ such components. With fewer than $t$
probes there, the test misses at least one entire path.
Write its vertices in order as $a,b,c,d,e,f$. Replace
$ab,de$ by $ae,bd$ as in Figure~\ref{fig:switch}. The new components
are a path on $a,e,f$ and a triangle on $b,c,d$.
Every degree stays the same and the component count increases by one.

In the edge array put the new edges in the two unread slots. In the
neighbor representation rewrite the lists on the six vertices, sorting
each if required. Their lengths and offsets do not change. All answers
to previous probes agree, so by induction the test follows the same
sequence of probes and accepts the modified pair. This contradicts
exactness. Thus it needs at least $t$ probes, and
Lemma~\ref{lem:paths} proves the assertion.
\end{proof}
\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.8cm,y=.8cm]
  \foreach \posx/\vertexname in {0/a,1/b,2/c,3/d,4/e,5/f}{%
    \node[gi point,label={[gi label]below:$\vertexname$}] (u\vertexname) at (\posx,0) {};
  }
  \draw[gi edge] (ub)--(uc)--(ud) (ue)--(uf);
  \draw[gi edge,Copper,densely dashed,line width=1pt] (ua)--(ub) (ud)--(ue);
  \draw[gi arrow] (5.75,0)--(7,0);
  \foreach \x/\y/\vertexname in {7.8/0/a,8.8/0/e,9.8/0/f,11.1/0/b,12.9/0/d}{%
    \node[gi point,label={[gi label]below:$\vertexname$}] (v\vertexname) at (\x,\y) {};
  }
  \node[gi point,label={[gi label]above:$c$}] (vc) at (12,.95) {};
  \draw[gi edge] (ve)--(vf) (vb)--(vc)--(vd);
  \draw[gi edge,Accent,line width=1.2pt] (va)--(ve) (vb)--(vd);
\end{tikzpicture}
\caption{Deleting $ab,de$ and inserting $ae,bd$ preserves every degree.}
\label{fig:switch}
\end{figure}

\subsection{The input representation}

If both lists must be read in full, charge the unread suffix after
rejection to the size of $H$. This adds at most $O(n+|E(H)|)$
operations. In total one must read all $|E(H)|$ edges.
For $G\sim\mathcal G(n,p)$ with $p=O(1/n)$, the expected time remains $O(n)$
when maximizing over targets with at most $Cn$ edges for fixed $C$.
Reading an unrestricted target alone can take $\Theta(n^2)$ time.

Now suppose the inputs are symmetric adjacency matrices with one entry
per address and no supplied edge counts, degrees or other summaries.
On two identical matrices the test must probe at least one of the two
positions for each unordered pair of distinct vertices in the second
matrix. Otherwise changing the two symmetric entries changes the edge count and
preserves all answers to probes. The resulting quadratic lower bound
holds even when the first graph is empty.

\Needspace{14\baselineskip}
\section{Canonical labeling and comparison}\label{sec:compare}

A canonical labeling algorithm with a good average bound on $G$ need
not have a good bound on $H$. We arrange the comparison so that $G$
bounds the work we are willing to do on $H$. The bounds depend on
isomorphism invariants such as the orders of connected components.

\subsection{Comparing invariants}

An integer color is invariant if every isomorphism carries a vertex to
one of the same color. A color class is called a cell. We order the
cells by color. An ordered list of cell sizes is an invariant even
when the order of the vertices inside the cells depends on the input.

In Algorithm~\ref{alg:comparison}, \textsc{Check} records its argument
on $G$ and compares it with the next recorded value on $H$.
A mismatch rejects the pair immediately, even inside a subroutine.
Otherwise \textsc{Check} returns its argument. For a condition this
is just its truth value.

In a round of color refinement each vertex records its old color
and the multiset of colors of its neighbors. Rank these records to
obtain new colors, as described below. Write \textsc{Refine} for
the indicated number of rounds. A discrete partition, with each cell
a singleton, gives an invariant order. We first test for this outcome
after two rounds from one color.

The symbol $\bot$ indicates a decline. When \textsc{Kernel} declines,
start \textsc{Name} afresh on the same working graph. It either
returns an ordered set $K$ of named vertices, the remaining induced
graph $J$ and its coloring $P$, or declines in turn. Only a second
decline calls for general canonization by \textsc{Exact} on the whole
graph. A whole-graph call on $H$ requires one on $G$. The argument
$X$ of \textsc{Order} is local. A returned order $(v_0,\ldots,v_{n-1})$
represents the numbering $\pi_X(v_i)=i$. Build this inverse index in
$O(n)$ time and use it in \textsc{SortedEdges} on the original list.

\begin{algorithm}[!htbp]
\caption{Canonical labeling and comparison}\label{alg:comparison}
\Fn{\FOrder{$X$}}{
  \lIf{$|V(X)|\Le1$}{\KwRet the unique numbering}
  $P\gets$ \FRefine{$X$, one cell, $2$}\;
  \lIf{\FCheck{$P$ is discrete}}{\KwRet the order of $P$}
  \lIf{\FCheck{$2|E(X)|>\binom n2$}}{$X\gets\overline X$}
  $\pi\gets$ \FKernel{$X$}\;
  \lIf{$\pi\ne\bot$}{\KwRet{$\pi$}}
  $S\gets$ \FSelect{$X$}\;
  \eIf{\FCheck{$S\ne\bot$}}{
    $(K,J,P)\gets S$\;
    \KwRet the order of $K$ followed by \FFinish{$J,P$}\;
  }{
    \KwRet{\FExact{$X$}}\;
  }
}
\BlankLine
\Fn{\FCompare{$G,H$}}{
  Read $G$ into neighbor lists, obtaining $n$ and $m$\;
  $\pi_G\gets$ \FOrder{$G$} \tcp*[r]{record checks}
  $L\gets$ \FEdges{$G,\pi_G$}\;
  \KwOutput{$L,\pi_G$}\;
  \lIf{the order read from $H$ differs from $n$}{\KwReject}
  \ForEach{entry of $H$ in input order}{
    \lIf{this is edge $m+1$ or neighbor entry $2m+1$}{\KwReject}
    Store the entry and update the count\;
  }
  \lIf{$|E(H)|\ne m$}{\KwReject}
  Form the neighbor lists of $H$\;
  $\pi_H\gets$ \FOrder{$H$} \tcp*[r]{compare checks}
  \lIf{\FEdges{$H,\pi_H$} $\ne L$}{\KwReject}
  \KwRet the isomorphism $\sigma(i)=\pi_H^{-1}\bigl(\pi_G(i)\bigr)$ for $i\in[n]$\;
}
\end{algorithm}

The input may give an edge stream with an end marker, or neighbor lists
with lengths or delimiters. Each entry occupies a constant number of
words. We assume valid inputs. For an edge stream, store the edges while
counting incidences. Prefix sums give offsets for filling both directions
of the neighbor lists in a second pass over the stored edges. For
neighbor lists take the entries $v$ in row $u$ with $u<v$ as the edge
records and rebuild both incidences together. In either representation
link each incidence to its reverse. An edge count may be supplied but
is unnecessary. Allocate space for the second input according to $n,m$,
irrespective of any larger length in its header. The cutoffs on the second
input bound the cost of reading and preparing both graphs by $O(n+m)$,
including all initialization. If the orders differ the pair is rejected
on reading the second order.

When $2m>\binom n2$, building the complement by a quadratic scan costs
$O(n+m)$. In either orientation a numbering that canonizes the working
graph canonizes the original graph, since the choice depends only on
$n,m$. Under a numbering, store the smaller endpoint of each original
edge first and sort the edges by two stable counting passes.

If all checks are invariant and the returned copies are canonical,
isomorphic inputs pass every check and give equal lists. Conversely,
equal lists give the isomorphism in Algorithm~\ref{alg:comparison}.
The output for $G$ is complete even if $H$ fails the first check.
We verify the subroutine properties below.

\subsection{Ranking integer lists}

A rank in a collection is the position of a value among the distinct
values in a specified order. All collections compared in one ranking
use the same order. The ranks within a graph are sufficient for the
algorithm. A rank by itself need not identify a value across unrelated
graphs.

\begin{lemma}\label{lem:lists}
A collection of $a$ integer lists of total length $P$, with entries in
$\{1,\ldots,M\}$, can be ranked in order of length and then
lexicographically in $O(a+P+M)$ operations. This includes sorting the
entries of each list if the lists represent multisets.
\end{lemma}

\begin{proof}
For multisets, sort all entries by list index and then by value within
each list, using stable counting passes in increasing order of key
significance. For every entry store its list length, its position, its
value and its address. Sort these records by length, position and value
in that order of priority. The first two fields are bounded by $P$.

For lists of length $h$ write $a_h$ for their number. At each position
replace the values in these lists by consecutive ranks and write them
back at the saved addresses. The new alphabet at that position has
size at most $a_h$. This preserves lexicographic order among lists
of that length.

Process each nonempty group of equal lengths from the last position
to the first. Initially the empty suffix has one rank. At a position
sort the $a_h$ pairs consisting of the current symbol and the rank of
the following suffix. Two counting passes take $O(a_h)$ time, including
initialization. The new ranks order the suffixes beginning at this
position. Induction gives the ranks for length $h$. Include a single
rank for empty lists when present and offset the ranks by the number
of distinct shorter lists. The total work after the initial sorts is
linear since $\sum_h(h+1)a_h=P+a$.
\end{proof}

A fixed number of extra integer fields of range $O(a+P+M)$ can
be included by further counting passes. For example, when refining a cell by a multiset of
neighbor colors we rank the multiset and then rank the pair consisting
of the old color and this rank. The first coordinate keeps different
old cells distinct. Thus one round on $u$ vertices with $h$ neighbor
entries and colors compressed to $1,\ldots,u$ costs $O(u+h)$.
The same rule applies to a symmetric zero-one matrix given by its
list of ones. A diagonal one contributes one entry.

\subsection{Exact labeling on a small set}

\begin{lemma}\label{lem:exact}
On $u$ vertices, a graph with vertex colors, or a set with colors on
vertices and ordered pairs, admits deterministic canonical labeling
in time bounded by a nondecreasing function
\begin{equation}\label{eq:exact}
                         f(u)=\exp\bigl(A_0\log^j(u+2)\bigr)
\end{equation}
for absolute constants $A_0>0$ and integer $j\Ge3$. The input colors may be arbitrary word
ranks. The cost includes local compression and recovery of the order
in the original indexing.
\end{lemma}

\begin{proof}
Keep the original indices and color dictionaries on the word RAM.
Number just the participating vertices locally. For each kind of color
replace the values used by their ranks among these values. Even
pairwise comparisons of the $O((u+1)^2)$ slots take only polynomial
time in $u$. For a graph use adjacency as a two-valued pair color. The canonical
copy must retain the vertex and pair colors in the new order.

For every ordered pair create a point carrying its color and two new
intermediate points of distinct types. Join the pair point through
the first intermediate point to the first endpoint and through the
second to the second endpoint. This also records diagonal pairs.
Use distinct types for original vertices and pair points and include
the appropriate color rank in each type. Every isomorphism of the
colored structure extends to this graph, and the two endpoint roles
show that its restriction recovers exactly the structure with locally ranked colors.

Encode the types by positive integers in a fixed order. Give each
constructed point of type $i$ exactly $i+2$ private leaves. The
nonleaves are precisely the constructed points and the leaf counts
recover their types. The resulting graph has $O((u+1)^4)$ vertices.

By \citet[Theorem~5]{Wiebking20}, a binary relation on a finite set
admits computation of a canonical labeling coset in quasipolynomial
time. Apply this result to adjacency. All representatives give the
same labeled relation. Use any one to read the original vertices in
order of their new labels. Compressing the colors preserved
their order and was injective on the values used. The resulting order
therefore canonizes the original colored instance. The empty instance
has the empty order.

Only local indices and ranks of $O(\log(u+2))$ bits enter the bit
computation. A polynomial overhead for encoding, decoding and sequential
tape simulation is absorbed in \eqref{eq:exact}, enlarging the fixed
constants if necessary. A local call initializes no array indexed by
the whole graph.
\end{proof}

We call this procedure \textsc{Exact}. When components computed with
separate local alphabets are compared, we put their original global
colors back before comparing the records. Two one-vertex components
with different global colors illustrate why this is necessary.

\subsection{Probability estimates}

For the graph of order $n$, set
\begin{equation}\label{eq:scales}
         b=\lceil\log(n+2)\rceil,\qquad
         \ell=\max(2,\lceil\log b\rceil),\qquad
         L=b^{j+3}.
\end{equation}
The lower bound $j\Ge3$ in Lemma~\ref{lem:exact} is for convenience.
Raising the exponent leaves the algorithm unchanged. It uses only
$b$ and $\ell$. All estimates use the original order $n$, even for
induced subgraphs.
Call an event \emph{negligible}
if its probability is at most $\exp(-\Omega(b^{j+2}))$ uniformly in
the range under discussion. A polynomial number of such bounds with
uniform constants can be summed. Multiplication by $\exp(O(b^j))$
still gives $o(1)$. For any fixed $c>0$, \eqref{eq:exact} also gives
\begin{equation}\label{eq:tiny}
            u\Le\exp(O(\ell^c))\quad\Longrightarrow\quad f(u)=n^{o(1)},
\end{equation}
since $\ell^{cj}=o(\log n)$. All time bounds are asymptotic. The
thresholds below separate the estimates for large $n$ and may give very
large constants. For example, if a local call costs at most $n$ for
$n\Ge n_0$, its cost for $n<n_0$ is bounded by the fixed value $f(n_0)$.
Correctness on these smaller inputs follows from the same deterministic
arguments.

\begin{lemma}\label{lem:tails}
If $Z$ is a sum of independent indicators or a Poisson variable with
mean $\mu$, then
\begin{equation*}
 \Pr(Z\Le\mu/2)\Le e^{-\mu/8},\qquad
 \Pr(Z\Ge t)\Le(e\mu/t)^t \quad(t\Ge\mu,\ t>0).
\end{equation*}
For a sum of independent indicators of variance $v>0$, the largest
point mass is $O(v^{-1/2})$.
\end{lemma}

\begin{proof}
For real $s$ we have $\mathbb E\bigl[e^{sZ}\bigr]\Le
\exp(\mu(e^s-1))$. Apply Markov's inequality with $s=-\ln 2$ or
$s=\ln(t/\mu)$, treating the degenerate cases directly.
For the mass bound use Fourier inversion. With success probabilities
$q_i$, the characteristic function at $x\in[-\pi,\pi]$ has modulus
\begin{equation*}
   \prod_i\bigl(1-4q_i(1-q_i)\sin^2(x/2)\bigr)^{1/2}
       \Le \exp\bigl(-2v x^2/\pi^2\bigr).
\end{equation*}
Integrating and dividing by $2\pi$ gives the bound.
\end{proof}

\begin{lemma}[Bounded differences]\label{lem:differences}
Let $Z$ be a function of at most $n$ independent variables. If changing
one variable changes $Z$ by at most $h>0$, then for $t>0$,
\begin{equation*}
       \Pr\bigl(Z>\mathbb E\bigl[Z\bigr]+t\bigr)\Le \exp(-2t^2/(nh^2)).
\end{equation*}
\end{lemma}

\begin{proof}
Reveal the variables successively and track the conditional mean
of $Z$. Given the past, its next increment has mean zero and lies in
an interval of length at most $h$, by averaging over the same remaining
variables. For any such increment the logarithm of its moment generating
function and its derivative vanish at zero. The second derivative is
a variance under exponential tilting, at most $h^2/4$ by comparison
with the midpoint of the interval. Thus each conditional exponential
moment at $s>0$ is at most $\exp(s^2h^2/8)$. Iterating this bound and
applying Markov's inequality with $s=4t/(nh^2)$ proves the result.
\end{proof}

\Needspace{12\baselineskip}
\section{Naming the branch vertices of the 2-core}\label{sec:kernel}

Consider a graph obtained by subdividing each edge of a multigraph and
attaching a rooted tree at each resulting vertex. Once the original
vertices have been ordered, a path can be described by its two endpoints
and the sequence of trees along it. We will use this description twice.
It gives a small relation to be canonized and it lets us recover an
order of all the vertices afterwards.

In Sections~\ref{sec:kernel}--\ref{sec:finish}, $G$ denotes the graph
supplied to the procedures and $m$ its edge count. The probability
estimates concern a sample from the stated law before the choice
between the input and its complement. We account for this choice in
Section~\ref{sec:time}.

\subsection{The decomposition}

For an integer $k\Ge1$ the $k$-core is the graph left by repeatedly
deleting vertices of current degree less than $k$. Any set inducing
minimum degree at least $k$ survives every deletion, so the final graph
is unique. Write $C$ for the vertex set of the $2$-core.

Every component outside $C$ is a tree with at most one edge to $C$.
Indeed, a cycle would survive. With two edges to $C$, the path joining
their exterior endpoints, together with the two edges, would enlarge
the core. This argument also applies when the exterior endpoints
coincide. A tree with no attachment is a free tree. At a core vertex
regard the vertex itself and all the trees attached there as one tree
rooted at that vertex.

Recall that a branch vertex has degree at least three in $G[C]$.
Set aside the cycle components of $G[C]$. Elsewhere replace each
maximal path with internal vertices of core degree two by an edge
between its branch endpoints, which may coincide. Direct edges
between branch vertices remain. The resulting
\emph{kernel} $J$ is a multigraph of minimum degree at least three
if nonempty. Write $\Delta$ for its maximum degree, taking zero for
the empty kernel and counting a loop twice.

Degree counters and a queue give the core in $O(n+m)$ time.
From each unused branch incidence follow the unique continuation at
every vertex of degree two until the next branch incidence. Mark both
ends of each traversed edge. This finds every suppressed path, including
returning paths, up to reversal. The remaining core edges give the cycles.
Searching the exterior finds the trees. This decomposition is preserved
by every isomorphism.

For each suppressed path we retain the trees rooted at its internal
vertices in order. Figure~\ref{fig:paths} shows how reversing a kernel
edge can change the order of these trees.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.9cm,y=.78cm]
  \node[gi root,label={[gi label]left:$x$}] (px) at (0,0) {};
  \node[gi root,label={[gi label]right:$y$}] (py) at (4,0) {};
  \node[gi point] (pt) at (2,1.25) {};
  \node[gi point] (ptl) at (2,2.05) {};
  \node[gi point] (pb) at (1.25,-1.2) {};
  \node[gi point] (pc) at (2.75,-1.2) {};
  \node[gi point] (pcl) at (2.75,-2) {};
  \draw[gi edge] (px)--(py) (px)--(pt)--(py) (px)--(pb)--(pc)--(py);
  \draw[gi edge,Copper] (pt)--(ptl) (pc)--(pcl);
  \draw[gi arrow] (5.05,0)--(6.65,0);
  \node[gi root,label={[gi label]left:$x$}] (qx) at (7.7,0) {};
  \node[gi root,label={[gi label]right:$y$}] (qy) at (11.7,0) {};
  \draw[gi edge] (qx)--(qy);
  \draw[gi edge] (qx) .. controls (8.8,1.65) and (10.6,1.65) .. (qy);
  \draw[gi edge] (qx) .. controls (8.8,-1.65) and (10.6,-1.65) .. (qy);
  \node[gi label,above] at (9.7,1.25) {$(B)$};
  \node[gi label,above] at (9.7,0) {$()$};
  \node[gi label,below] at (9.7,-1.25) {$(A,B)$};
\end{tikzpicture}
\caption{The three paths from $x$ to $y$ become parallel edges.
Here $A$ denotes a root alone and $B$ a root with one leaf.
The direct edge has an empty word. Reading the lower path from $y$
gives $(B,A)$.}
\label{fig:paths}
\end{figure}

\subsection{Two tests}

Fix
\begin{equation}\label{eq:radii}
                      r=\ell^2,\qquad R=\ell^8.
\end{equation}
For each branch vertex count its neighbors of degree one in $G$ before
peeling. Mark the vertex by one bit recording whether this count is
positive. A candidate has at least $\ell^5$ such neighbors. The bit suffices
for the comparison of local trees.

A ball in $J$ is the rooted multigraph induced by the vertices within
the stated distance of its center. A tree ball has no loop or
parallel edges. The first test in
Algorithm~\ref{alg:kernel} limits the total cost of examining balls.
Among candidates with a tree ball of radius $3r$ we compare the rooted
trees of radius $r$ with their vertex marks. A candidate is a
\emph{seed} if its type occurs only once in this comparison. Order the
seeds by type and give them consecutive names.
Algorithm~\ref{alg:messages} uses the seeds to give the other branch
vertices invariant colors. A singleton color occurs just once in
the kernel. The second test limits the number of branch
vertices with nonsingleton colors.

\begin{algorithm}[!htbp]
\caption{Ordering the branch vertices}\label{alg:kernel}
\Fn{\FKernel{$G$}}{
  Find the $2$-core and retain the attached trees, free trees and cycle components\;
  $J\gets$ the kernel obtained by suppressing degree-two paths\;
  $A\gets\varnothing$\;
  \ForEach{$v\in V(J)$}{
    $t\gets$ the number of leaf neighbors of $v$ in $G$ before peeling\;
    Mark $v$ if and only if $t>0$\;
    \lIf{$t\Ge\ell^5$}{insert $v$ into $A$}
  }
  \lIf{\FCheck{$|A|(1+\Delta)^{3r+2}>n$}}{\KwRet{$\bot$}}
  \ForEach{$v\in A$}{
    \If{the radius-$3r$ ball at $v$ in $J$ is a tree}{
      Retain $v$ and its marked radius-$r$ tree\;
    }
  }
  Rank the retained trees by rooted type\;
  $S\gets$ the retained candidates of unique type, named in rank order\;
  $c\gets$ \FMessages{$J,S,R$}\;
  $Q\gets\{v\in V(J): c(v)\text{ occurs more than once}\}$\;
  \lIf{\FCheck{$|Q|$} $>2^{\ell^{10}}$}{\KwRet{$\bot$}}
  Order $V(J)\setminus Q$ by color and rank the trees at all core vertices\;
  \ForEach{kernel edge from $x$ to $y$}{
    $w\gets$ the word of tree ranks along the interior of its path from $x$ to $y$\;
    \eIf{$x=y$}{
      Record the smaller of $w$ and its reversal at $(x,x)$\;
    }{
      Record $w$ at $(x,y)$ and its reversal at $(y,x)$\;
    }
  }
  Group words by ordered endpoint pair and rank the nonempty multisets by content\;
  Color each $v\in Q$ by $c(v)$, its tree rank and its records to ordered vertices\;
  Color each pair in $Q$ by its multiset rank, reserving a rank for no paths\;
  Append the order from \FExact{the colored relation on $Q$}\;
  Restore the paths, trees and cycles in record order\;
  \KwRet the resulting numbering\;
}
\end{algorithm}

We begin with the comparison of marked trees.

\begin{lemma}\label{lem:trees}
A forest of rooted trees with marks from a fixed finite alphabet can
be ranked at its roots and traversed canonically in time linear in
its size. The same bound holds for free trees and for cycles with
rooted trees attached.
\end{lemma}

\begin{proof}
Group the vertices of the rooted forest by depth from their respective
roots. Starting at the deepest level, rank the mark of a vertex and
the multiset of ranks of its children. At each depth use one common
ranking for the whole level and save the ordered child lists.
Lemma~\ref{lem:lists} charges the size of the level and the next deeper
one. Induction shows that equal ranks at the same depth characterize
isomorphic rooted subtrees. All roots occur at depth zero.
Preorder traversal in child rank order is canonical since permuting
equal children exchanges identical consecutive subtrees.

In each free tree peel the leaves in simultaneous layers until one
vertex or one edge remains. Use the last vertex as root, or subdivide
the last edge by a specially marked root. Delete the artificial root
from the resulting order and restore the edge. The layers are invariant
and can be found by degree counters in linear time.

For cycles, rank all attached rooted trees together. In each direction
of a cycle take a least cyclic rotation of the word of ranks by the
linear algorithm of \citet{Shiloach81}. Retain the smaller word and
rank all the retained words by Lemma~\ref{lem:lists}. Equal minima give
the same sequence of rooted tree types. Traverse the attached trees
in the chosen cyclic order, retaining the root positions for the
cycle edges. The total word length is the number of cycle vertices.
\end{proof}

\subsection{Two incoming messages}

Each kernel edge, even a loop, gives two opposite arcs. A walk is
nonbacktracking if no arc is followed immediately by its opposite.
For each arc take the least pair
\begin{equation*}
                   (\text{walk length},\ \text{seed name})
\end{equation*}
in lexicographic order among nonbacktracking walks starting at a seed,
ending with that arc and of length at most $R$. If there is no such
walk the arc has no message. Each seed keeps its name. At each
nonseed take the two least messages on distinct incoming arcs,
or all messages if fewer arrive. Equal pairs on
two arcs count twice. Use different tags for names and lists.

\begin{algorithm}[!htbp]
\caption{Nonbacktracking messages from the seeds}\label{alg:messages}
\Fn{\FMessages{$J,S,R$}}{
  Initialize an empty FIFO queue\;
  \lForEach{$v\in V(J)$}{$L_v\gets()$}
  \ForEach{seed $s\in S$ in increasing name order}{
    \lForEach{arc $a$ leaving $s$}{\FEnqueue{$a,1,s$}}
  }
  \While{the queue is nonempty}{
    $(a,t,s)\gets$ \FDequeue{}\;
    $v\gets$ the head of $a$\;
    \lIf{$v\in S$ or $|L_v|=2$}{\KwContinue}
    Append $(t,s)$ to $L_v$\;
    \lIf{$t=R$}{\KwContinue}
    \eIf{$|L_v|=1$}{
      $a_v\gets$ the reverse arc of $a$\;
      \lForEach{arc $a'\ne a_v$ leaving $v$}{\FEnqueue{$a',t+1,s$}}
    }{
      \FEnqueue{$a_v,t+1,s$}\;
    }
  }
  \KwRet the seed names on $S$ and the lists $L_v$ elsewhere, with distinct tags\;
}
\end{algorithm}

\begin{lemma}\label{lem:queue}
Algorithm~\ref{alg:messages} computes these invariant colors in $O(n+m)$
time.
\end{lemma}

\begin{proof}
The queue is ordered by length and, at equal length, by seed name.
This holds at initialization. Processing one length in name order
appends the next length in name order. A walk visiting a seed after
its start and before its last arc can be shortened by starting at that
seed. Its suffix remains nonbacktracking and has the same last arc.
Thus at a seed the initial outgoing messages suffice.

For any outgoing arc of a nonseed, only the opposite incoming arc
is forbidden. The first arrival is thus best for every outgoing arc
except its opposite. The next arrival on a different arc is best for
the saved opposite. Each outgoing arc is used at most once by this
rule, so successive arrivals are indeed on distinct arcs. No extension
of length greater than $R$ is needed. Induction on length now proves
that each reachable arc receives its minimum, since the last arc of
a prefix determines which continuations are allowed. The order of
tied arrivals can change the saved arc but cannot change any outgoing
minimum or the list of pairs.

Only the first arrival scans the adjacency list. The second takes
constant time. Each arc enters the queue at most once.
Rank the lists by Lemma~\ref{lem:lists}, using $R=O(n)$
and at most $n$ seed names.
\end{proof}

\subsection{Completing the order}

\begin{proposition}\label{prop:kernel}
Algorithm~\ref{alg:kernel} takes $O(n+m)$ time on every input, including
when it declines. Both tests are invariant. When it succeeds, it
returns a canonical labeling.
\end{proposition}

\begin{proof}
With no candidates the first test passes immediately. Otherwise
multiply with a cap at $n+1$. Searching a ball of radius $3r$, including
the boundary incidences needed to test for extra edges, costs
$O((1+\Delta)^{3r+2})$. Use one visited array with a fresh timestamp
per search. A failed first test avoids all searches. On passing, the
total size of the searches and of the copies of trees to be ranked
is $O(n)$. Lemmas~\ref{lem:trees} and~\ref{lem:queue} give the seed names
and the kernel colors in linear time.

Let $Q$ consist of the branch vertices with nonsingleton colors.
Check its cardinality before ordering the vertices in it. The test
against $2^{\ell^{10}}$ can compare bit lengths before forming the
power, so no integer larger than $n+1$ is needed for this cutoff.
Both checks depend only on invariant data. On passing, first order
the branch vertices outside $Q$ by color.

Rank the rooted trees at all core vertices together. For a path between
distinct branch vertices record, in each direction, the word of rooted
ranks of its internal vertices. For a returning path keep a single
word, the smaller of the two directions. For each ordered pair of
branch vertices group the corresponding words into a multiset. In
particular a loop contributes to a diagonal pair. A pair with no
connecting path in the decomposition gets the empty multiset.
A direct edge contributes one occurrence of the empty word.

Only nonempty multisets require records. Group by endpoints using
counting passes and rank first the words and then the multisets by
Lemma~\ref{lem:lists}. Each path contributes each internal vertex at
most twice. The number of words and the total length are $O(n+m)$.
Keep the rank dictionaries. During this grouping, set aside the records
with both endpoints in $Q$, using local indices there.

For a vertex in $Q$ use its kernel color, its rooted rank and its
list of nonempty records to already ordered branch vertices, indexed
by their positions in that order. The reverse words are determined by
the forward ones. Obtain the lists by sorting just the nonempty records
by vertex and position. Write each position and multiset rank as two
consecutive entries, then rank the resulting tuples together.
On $Q$ itself use the multiset ranks as ordered-pair colors, with a
reserved value for the empty multiset. The only dense table needed has
$|Q|^2$ entries. Since $|Q|\Le2^{\ell^{10}}$, building the table
and applying Lemma~\ref{lem:exact} to append an order of $Q$ costs
$n^{o(1)}$ by \eqref{eq:tiny}. This estimate applies even if the
cutoff permits all branch vertices to enter $Q$.

After all branch vertices, visit their attached trees in branch order,
omitting the already listed roots. Orient nonloops from the smaller
endpoint in the final order. Sort paths by their final endpoint numbers
and then by word rank in the chosen direction using stable counting
passes. Visit each internal vertex with its attached tree.
Finally append the ordered cycle components and the free trees, in
separate groups as in Lemma~\ref{lem:trees}. For an empty kernel only
the last two groups remain.

The records on the already ordered branch vertices are fixed by their
invariant order. Isomorphisms preserve the rank dictionaries since each
ranking acts on the same collection of values on isomorphic inputs.
Together with these records and dictionaries, the labeled relation on
$Q$ determines all path multisets and attached tree types. In particular,
every color-preserving automorphism on $Q$ extends to an automorphism
of $G$. Fix the other branch vertices, match paths of equal words
between corresponding endpoints and use rooted isomorphisms on all
matched trees. Keep the separate cycle components and free trees fixed.

It follows that any order returned by \textsc{Exact} giving this labeled
relation yields the same ordered graph. Ties in the restoration exchange
pieces with the same internal records and attachments. Reversing a
tied loop also leaves the sequence of tree types unchanged. Recording
the original vertices as we visit them gives the required numbering
within the linear bound.
\end{proof}

\Needspace{14\baselineskip}
\section{Random leaves in the sparse range}\label{sec:sparse}

In the homogeneous model we can use the kernel even when the average
degree tends to a large fixed constant. The kernel itself can have
linear order. We show that two messages locate each branch vertex
apart from a small set near short cycles.

Fix any constant $D\Ge1$. All estimates in this section are uniform
in the indicated range of $p$, with constants allowed to depend on
$D$. The algorithm does not use $D$. Recall $L=b^{j+3}$ from
\eqref{eq:scales}.

\begin{proposition}\label{prop:sparse}
For $G\sim\mathcal G(n,p)$ with $0\Le np\Le D$, a decline by
Algorithm~\ref{alg:kernel} is negligible.
\end{proposition}

The maximum degree of $G$ exceeds $L$ with probability at most
$n(eD/L)^L$ by Lemma~\ref{lem:tails}.
This is negligible. If $np\Le1/16$, a core of size $a$ spans at least
$a$ edges. Thus
\begin{equation*}
 \Pr(|C|\Ge L)
 \Le \sum_{a=L}^n\binom na\binom{\binom a2}{a}p^a
 \Le \sum_{a=L}^{\infty}(e^2np/2)^a
 \Le \exp(-\Omega(L)).
\end{equation*}
With at most $L$ core vertices the first test's product is at most
$L(1+L)^{3r+2}=\exp(O(\ell^3))=n^{o(1)}$. The second test passes
since $L\Le 2^{\ell^{10}}$ for large $n$. Now assume $1/16\Le np\Le D$.

The two radii in \eqref{eq:radii} serve different purposes. We compare
marked trees only out to distance $r$. Even the test for cycles out
to distance $3r$ costs just $\exp(O(\ell^3))$ per candidate when
$\Delta\Le L$. We will show that candidates are rare enough to pay
for this work. At the larger distance $R$ a single branch of a tree
ball has so many vertices that it is very likely to contain a candidate.
Messages travel this far without a separate search from each seed.

\subsection{Short cycles in the kernel}

Condition on $C$ and the degrees within $G[C]$. The graph on $C$ is
uniform over simple realizations of these degrees. Indeed, every
realization has minimum degree at least two when $C$ is nonempty.
The condition on the exterior is exactly that it be a forest with
at most one attachment to $C$ from each tree. This condition is the
same for all realizations, and their edge counts agree.

We use a uniform pairing of distinct half-edges, with the prescribed
number at each vertex. We need only a coarse lower bound on the
probability that the pairing is simple.

\begin{lemma}\label{lem:simple}
For sufficiently large $L$, consider degrees at most $L$ on at most
$n$ vertices with even sum $M>3L^4$. A uniform pairing is simple
with probability at least
$\exp(-O(L^2\log n))$. Given simplicity the graph is uniform over
simple realizations.
\end{lemma}

\begin{proof}
Count a loop and an unordered pair of parallel nonloop edges as one
defect each. For degrees $d_v$ their respective expected counts are
\begin{equation*}
    \frac{\sum_v\binom{d_v}{2}}{M-1}=O(L),\qquad
    \frac{2\sum_{v<w}\binom{d_v}{2}\binom{d_w}{2}}
              {(M-1)(M-3)}=O(L^2).
\end{equation*}
At least half the pairings have at most $cL^2$ defects for an absolute
constant $c$. In such a pairing take an offending edge $xy$, allowing
$x=y$. Choose a nonloop edge $ab$ whose endpoints lie outside the
closed neighborhoods of $x$ and $y$. At most $2L(L+1)$ edges meet
those neighborhoods and at most $cL^2$ are loops. For large $L$ their
sum is less than $M/2$, so such an edge exists. Re-pair the four
half-edges to form $xa$ and $yb$. These distinct edges create no
defects and remove at least one.

Make the choices by a fixed rule. From a final simple pairing there
are $O(M^2)$ choices per reverse step, since we choose just two pairs
and a re-pairing. Including the number of steps, at most $M^{O(L^2)}$
initial pairings lead to each final pairing. Now $M\Le nL$. This proves
the probability bound. Each simple realization has $\prod_v d_v!$
pairings, proving uniformity.
\end{proof}

\begin{lemma}\label{lem:cycles}
In the pairing for the core degrees, all at most $L$, suppress vertices
of degree two before conditioning on simplicity. For integers $q,t\Ge1$
the probability of $t$ vertex-disjoint cycles of lengths at most $q$
in the resulting kernel is at most
\begin{equation}\label{eq:cycles}
                       \frac{\bigl(q(3L)^q\bigr)^t}{t!}.
\end{equation}
Loops and pairs of parallel edges count as cycles of lengths one and two.
\end{lemma}

\begin{proof}
Let $h$ count the branch half-edges. If $h=0$ we are done. Following
each such half-edge through degree-two vertices induces a matching on these $h$
half-edges. Components consisting only of degree-two vertices use
none of them. Every permutation of the branch half-edges preserves
the pairing law and permutes the induced matching accordingly.
Thus the matching is uniform.

Fix an ordered list of $t$ cycle lengths of sum $w$. Disjoint cycles
use $w$ branch vertices, so $3w\Le h$. For each vertex position specify
the ordered incoming and outgoing half-edges at one branch vertex.
There are at most $(hL)^w$ specifications since
$\sum_v d_v(d_v-1)\Le hL$ over branch vertices. A valid specification
requires $w$ disjoint matched pairs, with probability
\begin{equation*}
              \prod_{i=0}^{w-1}\frac{1}{h-2i-1}\Le(3/h)^w.
\end{equation*}
There are at most $q^t$ lists and $w\Le qt$. Every family of the required
kind supplies at least $t!$ ordered descriptions. Dividing the expected
number of descriptions by $t!$ proves \eqref{eq:cycles}.
\end{proof}

\begin{lemma}\label{lem:balls}
Outside a negligible event, at most $\exp(O(\ell^9))$ branch vertices
have a ball of radius $4R$ in $J$ that contains a cycle.
\end{lemma}

\begin{proof}
Discard internal degree sequences of maximum degree above $L$. Their
total probability is negligible by the degree estimate above.
For each remaining sequence with at most $L^4$ branch vertices the
conclusion already holds. Otherwise the sum of the core degrees
exceeds $3L^4$. Take
\begin{equation*}
               q=8R+1,\qquad t=\lceil\exp(c_0\ell^9)\rceil.
\end{equation*}
By \eqref{eq:radii} and \eqref{eq:scales},
$\log(q(3L)^q)=O(\ell^9)$. Choose $c_0$ large enough that
$t!\Ge(t/e)^t$ makes the bound in Lemma~\ref{lem:cycles} at most
$\exp(-\Omega(t\ell^9))$. Conditioning the original core pairing
on simplicity costs at most a factor $\exp(O(L^2\log n))$ by
Lemma~\ref{lem:simple}. Both $L^2\log n$ and $b^{j+2}$ are
$\exp(O(\ell))$, so the resulting probability is negligible.

An edge of a ball of radius $4R$ outside a breadth-first tree rooted
at its center gives a cycle of length at most $q$ inside the ball.
A maximal vertex-disjoint family of cycles of length at most $q$ meets every such cycle. Each
center in question is therefore within distance $4R$ of a vertex on
a selected cycle. With fewer than $t$ selected cycles this accounts
for at most $tq(1+L)^{4R+1}=\exp(O(\ell^9))$ centers. The estimates are
uniform in the degree sequence, so we may average over it and over $C$.
\end{proof}

\subsection{The conditional distribution of the leaves}

We return to the original law of $G$. We will use Lemma~\ref{lem:balls}
only by adding its exceptional probability at the end. In particular
we do not condition on the maximum degree of $G$ when exposing the
leaf counts.
Let $I$ be the set of isolated vertices of the graph induced on
$[n]\setminus C$. Reveal $C$, the graphs induced on $C$ and on its
complement, and every edge to $C$ from the exterior outside $I$.
This fixes $I$ and $J$, leaving only the edges from $I$ to the core
unknown.

\begin{lemma}\label{lem:isolated}
For some $\gamma_D>0$ the bound $|I|\Ge\gamma_D n$ fails with
probability at most $\exp(-\Omega_D(n))$.
\end{lemma}

\begin{proof}
Fix a set of $k=\lfloor n/(8D)\rfloor$ vertices. Its internal edge count
has mean at most $k/16$. By Lemma~\ref{lem:tails} it is at most $k/4$
except with probability at most $(e/4)^{k/4}$. Thus at least half
of the vertices have no neighbor in the set. Given the induced graph,
each such vertex has no neighbor outside with probability
$(1-p)^{n-k}\Ge e^{-2D}$ for large $n$, independently across the
vertices. Apply the lower tail of Lemma~\ref{lem:tails} and observe
that every isolated vertex of $G$ belongs to $I$.
\end{proof}

\begin{lemma}\label{lem:leaves}
Fix revealed data with $|I|\Ge\gamma_D n$. For events determined by
leaf counts at branch vertices, one may bound their probabilities
using independent Poisson variables of common mean
\begin{equation*}
                     \mu=\frac{|I|p}{1-p+|C|p}
\end{equation*}
and multiply the resulting probability by $O(\sqrt n)$.
For a Poisson variable $Y$ of this mean the mark and candidate
probabilities are $\pi=\Pr(Y>0)$ and $\rho=\Pr(Y\Ge\ell^5)$,
respectively. Then
\begin{equation}\label{eq:marks}
 \min(\pi,1-\pi)\Ge c_D,\qquad
 e^{-O_D(\ell^5\log\ell)}\Le\rho\Le e^{-\Omega(\ell^5\log\ell)}
\end{equation}
for some constant $c_D>0$.
\end{lemma}

\begin{proof}
Fix a possible exposure. A completion has core $C$ exactly when each
vertex of $I$ has at most one neighbor in $C$. Two neighbors would
put that vertex in the core. Conversely, allowed choices add only
leaves or isolated vertices, leaving the core and hence $J$ unchanged.
The constraints on vertices of $I$ are separate and involve disjoint
edges, so the choices are conditionally independent. For one vertex
the probabilities of no neighbor and of any particular neighbor in
$C$ are respectively
\begin{equation*}
            \frac{1-p}{1-p+|C|p},\qquad
            \frac{p}{1-p+|C|p}.
\end{equation*}
This gives all leaves at branch vertices. By the product mass formula,
the $|C|+1$ multinomial counts have the law of independent Poisson
counts with means $|I|$ times these probabilities, given a total of $|I|$.
The sum is Poisson with mean $|I|$, so conditioning costs $O(\sqrt n)$
by Stirling's formula.

Since $1/16\Le np\Le D$, we have $\mu\Le2D$ and
$\mu\Ge\gamma_D/(16(1+D))$.
The two mark probabilities are $1-e^{-\mu}$ and $e^{-\mu}$.
For the candidate probability use the mass at $\ell^5$ for the lower
bound and Lemma~\ref{lem:tails} for the upper bound. In particular
\begin{equation*}
          e^{-\mu}\frac{\mu^{\ell^5}}{(\ell^5)!}
              \Ge \exp(-O_D(\ell^5\log\ell)),
\end{equation*}
giving \eqref{eq:marks}.
\end{proof}

In the independent experiment the candidate count is dominated by a
binomial variable with $n$ trials and probability $\rho$. By
\eqref{eq:marks}, its mean is $o(n e^{-\ell^5})$. The threshold
$n e^{-\ell^5}=n^{1-o(1)}$ therefore gives a negligible upper tail
by Lemma~\ref{lem:tails}, even after the factor in Lemma~\ref{lem:leaves}.
Averaging and using Lemma~\ref{lem:isolated} gives the same conclusion
for $G$. Separately we have $\Delta\Le L$ outside a negligible event.
Since $(1+L)^{3r+2}=\exp(O(\ell^3))$, the first test passes outside
a negligible event.

\subsection{Distinct marked trees}

The candidate test is deliberately omitted from the next comparison.
We first bound the probability of any repeated type among all centers
with the requisite tree balls. We may then select candidates using the
very same leaf counts.

\begin{lemma}\label{lem:marktype}
Fix a rooted tree of height $h\in\{r-1,r\}$ in which every vertex
at depth less than $h$ has at least two children. Mark its vertices
independently with probability $\pi$ satisfying \eqref{eq:marks}.
The probability of any specified unordered rooted marked type is at most
$\exp(-\Omega(2^{h-\lfloor r/2\rfloor}))$.
\end{lemma}

\begin{proof}
Put $h_0=\lfloor r/2\rfloor$. Let $a_i$ be the supremum of the
probabilities of individual types for trees of height $i$ satisfying
the branching condition. At depth $h_0$ in a tree of height $h_0$
there are at least $2^{h_0}$ vertices, and the type specifies the
number marked there. Lemma~\ref{lem:tails} gives
\begin{equation*}
        a_{h_0}\Le O\bigl((2^{h_0}\pi(1-\pi))^{-1/2}\bigr)\Le1/4
\end{equation*}
for large $n$. For $i>h_0$ leave unexposed just the subtrees at two
fixed children of the root. From the prescribed multiset of child
types remove the types already seen. At most two assignments to the
two unexposed children remain, and their marked subtrees are independent.
Hence $a_i\Le2a_{i-1}^2$. Iterating $2a_i\Le(2a_{i-1})^2$ proves the
claim.
\end{proof}

\begin{lemma}\label{lem:distinct}
Outside a negligible event the marked balls of radius $r$ at all branch
vertices having a tree ball of radius $3r$ have distinct rooted types.
\end{lemma}

\begin{proof}
Fix the exposure in Lemma~\ref{lem:leaves}. In the independent
experiment expose one of two disjoint balls. Lemma~\ref{lem:marktype}
applies to the other since $J$ has minimum degree at least three.

For centers at distance at most $2r$ both balls lie in the tree ball
of radius $3r$ about the first center. At each center just one branch
points along the path between them. A rooted isomorphism must map
at least one branch off the path to another off the path.
These two disjoint subtrees have height $r-1$ and satisfy the
branching condition, so the same comparison applies.

For each of at most $n^2$ pairs of centers there are at most $n^2$
choices of branches. The bound
\begin{equation*}
             n^4\exp\bigl(-\Omega(2^{r-1-\lfloor r/2\rfloor})\bigr)
\end{equation*}
remains negligible with factor $O(\sqrt n)$ as
$r=\ell^2$ and $b^{j+2}=\exp(O(\ell))$. Use
Lemmas~\ref{lem:leaves} and~\ref{lem:isolated}.
\end{proof}

\subsection{Locating a vertex between two seeds}

\begin{lemma}\label{lem:locate}
Except on a negligible event, if the first test passes, every branch
vertex with a tree ball of radius $4R$ has a color unique in the whole
kernel after Algorithm~\ref{alg:messages}.
\end{lemma}

\begin{proof}
Fix such a vertex $v$ in the revealed kernel. In each incident branch
there are at least $2^{R-1}$ vertices at distance $R$. In the independent
experiment of Lemma~\ref{lem:leaves}, the probability that any such
branch at any center has no candidate at distance $R$ is at most
\begin{equation*}
                    n^2\exp(-\rho\,2^{R-1}).
\end{equation*}
Here $R=\ell^8$ and $\rho\Ge\exp(-O_D(\ell^5\log\ell))$. The bound remains
negligible after restoring the conditioning and averaging as before.
Each candidate so found has a tree ball of radius $3r$, since
$R+3r\Le4R$. By Lemma~\ref{lem:distinct} they are all seeds outside
a further negligible event.

The result is automatic for a seed. Each incident branch supplies a
walk from a seed of length $R$. If $v$ is not a seed,
Lemma~\ref{lem:queue} gives a message on every incoming arc,
of which $v$ retains two. Every nonbacktracking walk of
length at most $R$ ending at $v$ stays in its tree ball and is a simple
path there. Thus the recorded sources are distinct seeds on different
branches. The first path followed by the reverse of the second is the
unique path between those seeds in the ball.

Any $w$ in $J$ of the same color gives a walk between the same seeds
with the same two lengths. The walk is nonbacktracking
even at $w$, since the two incoming arcs there are distinct. It starts
within distance $R$ of $v$ and has length at most $2R$, so it lies
in the tree ball about $v$. It must be the same path. The recorded
length from the first seed fixes the position, giving $w=v$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:sparse}]
The case $np\Le1/16$ was settled at the start of the section.
Otherwise the first test passes outside a negligible event.
When it passes and the conclusions of Lemmas~\ref{lem:balls}
and~\ref{lem:locate} hold, all vertices left in $Q$ have a cycle in their
ball of radius $4R$. Thus
\begin{equation*}
                      |Q|\Le\exp(O(\ell^9))\Le 2^{\ell^{10}}
\end{equation*}
for large $n$. The second test passes as well. A union bound suffices
because the two lemmas give bounds under the original graph law.
\end{proof}

\Needspace{12\baselineskip}
\section{Naming vertices in disjoint batches}\label{sec:batches}

A random set of vertices with individual names is useful because
every other vertex can report its neighbors in that set. For a
deterministic algorithm we must obtain the names from the graph itself.
Moreover, if we use too many edges to find the names, the remaining
adjacencies may have little randomness left. We first describe a
procedure that uses an edge only when an endpoint retires. The next
section constructs its starting colors and reserves the edges needed
after the procedure ends.

\subsection{Sending colors once}

Work within a set of $N$ vertices. We are given a subset $W$ of size
at least $N/16$, its induced graph and an ordered partition of $W$.
In this section use the absolute constants
\begin{equation}\label{eq:naming-constants}
 d=2^{20},\qquad h_0=40,\qquad r_0=2^{14},\qquad
 \eta=\frac{(2^{-h_0}d/8)^{128}}{2000\cdot128!}.
\end{equation}
Every initial cell must have size at most $2^{-r_0}N$. Our choices
keep the later inequalities simple. They give very large thresholds
for $N$.

A batch $S$ consists of ordered cells of unused vertices.
For $s=2^{-h}$ and $\beta=2^{-r}$ we require
\begin{equation}\label{eq:batch}
       sN\Le |S|\Le 2sN,\qquad
       |C|\Le\beta N\quad\text{for every cell $C$ of $S$}.
\end{equation}
Here $|S|$ counts vertices. A send retires all of $S$ and gives each
remaining vertex the sorted list of its neighbors' cell numbers
in $S$, with repetitions. We call this list a word. Discard empty
words and group equal words, in order of length and then
lexicographically. A receiver whose word is empty remains available
for future sends. We can forget the previous colors of all receivers.

In Algorithm~\ref{alg:batches}, \textsc{Prefix}$(P,h,r)$ skips cells
of $P$ larger than $2^{-r}N$ and takes the shortest prefix of the
remaining cells reaching $2^{-h}N$ vertices. A shortage or a failure
of \eqref{eq:batch} makes the procedure decline. We also require
$h\Ge h_0$ and $h+1\Le r\Le\lfloor(\log N)/8\rfloor$ at every prefix.
The set $U$ is shared with \textsc{Send}. A decline anywhere returns
$\bot$ from \textsc{Batches}.

\begin{algorithm}[!htbp]
\caption{Naming receivers by disjoint batches}\label{alg:batches}
\Fn{\FSend{$S$}}{
  Remove the vertices in $S$ from the current unused set $U$\;
  \lIf{$|U|<N/32$}{decline}
  \ForEach{cell $C$ in the ordered batch $S$}{
      \ForEach{incidence $xy$ with $x\in C$ and $y\in U$}{
          Append the local rank of $C$ to the new word at $y$\;
      }
  }
  \KwRet the ordered classes of equal nonempty words\;
}
\BlankLine
\Fn{\FBatch{$W,P,N$}}{
  $U\gets W$, $(h,r)\gets(h_0,r_0)$, $i\gets0$, $z\gets\lfloor(\log N)/16\rfloor$\;
  \lIf{$z\Le r_0$}{\KwRet{$\bot$}}
  $S\gets$ \FPrefix{$P,h,r$}\;
  \While{true}{
    $P\gets$ \FSend{$S$}\;
    $(h,r)\gets(2h,2(r-h)-20)$\;
    $S\gets$ \FPrefix{$P,h,r$}\;
    \eIf{$r\Ge z$}{
      $g\gets h_0$\;
    }{
      $g\gets h_0+i+1$\;
    }
    \While{$h>g$}{
      $P\gets$ \FSend{$S$}\;
      $(h,r)\gets(h-1,r-h-20)$\;
      $S\gets$ \FPrefix{$P,h,r$}\;
    }
    \lIf{$g=h_0$}{\KwBreak}
    $i\gets i+1$\;
  }
  $P\gets$ \FSend{$S$}\;
  $K\gets$ the singleton vertices of $P$ in cell order\;
  \lIf{$|K|<\eta N$}{\KwRet{$\bot$}}
  \KwRet{$K$}\;
}
\end{algorithm}

\begin{lemma}\label{lem:batchwork}
The procedure is invariant under color-preserving isomorphisms and
costs $O(N+m)$ time on every input with $m$ edges, including on decline.
\end{lemma}

\begin{proof}
All choices use ordered cells, with no choice among vertices in a cell.
A single array indexed by vertices, with one timestamp per entry,
gives local indices to just the receivers reached in a send. Use
consecutive numbers for sender cells. By Lemma~\ref{lem:lists} a send
and the next prefix cost
\begin{equation*}
               O\left(1+|S|+\sum_{x\in S}\deg(x)\right).
\end{equation*}
In particular we do not scan the unused set to find the empty words.
The receiver count is maintained by subtraction. The initial prefix
costs $O(N)$ and the batches are disjoint. All size tests use integer
comparisons, with bit lengths for the logarithms. Even the fixed
rational threshold $\eta$ requires only a constant number of words.
\end{proof}

\subsection{A supply of small cells}

For the analysis, expose $W$, its ordered partition and a fixed bit
for each pair in $W$. Write each edge indicator as its fixed bit plus
an auxiliary bit modulo two. The entries of $G[W]$ remain unexposed
though available to the algorithm. Given this initial exposure and
all other auxiliary bits, assume each auxiliary bit has probability in
\begin{equation}\label{eq:bitbounds}
                        [d/(4N),4d/N]
\end{equation}
of being one. We require the bounds for each conditioning of positive
probability. Averaging preserves them given any function of the other
bits. We can therefore expose all incidences of retired senders. Pairs
between unused vertices remain uninspected.

\begin{lemma}\label{lem:renew}
Assume \eqref{eq:bitbounds}. Before a send, suppose
\eqref{eq:batch} holds, $h_0\Le h=O(1+\log\log N)$, $r\Ge h+1$,
and at least $N/32$ receivers remain outside $S$. For $k\in\{1,2\}$ set
\begin{equation*}
                     r'=k(r-h)-20
\end{equation*}
and suppose $1\Le r'\Le(\log N)/8$. Except with conditional probability
at most $\exp(-\Omega(N^{2/3}))$, at least $2s^kN$ receivers belong to
nonempty word classes of size at most $2^{-r'}N$.
\end{lemma}

\begin{proof}
Call a receiver row into $S$ good if it has exactly $k$ auxiliary ones in
distinct sender cells. Even given all other receiver rows into $S$,
a row is good with probability at least
\begin{equation}\label{eq:good-row}
 \frac{(sN/2)^k}{k!}\left(\frac d{4N}\right)^k(1-4d/N)^{2sN}
                   \Ge \frac{(ds)^k}{512}.
\end{equation}
At least $sN/2$ positions lie outside the first chosen cell.
For each set of positions prescribe the entire row and apply
\eqref{eq:bitbounds} successively. The last factor is at least
$1/2$ for large $N$ since $ds\Le 2^{-20}$.

For a prescribed word, the probability of a good row yielding that
word is at most $(4d\beta)^k$. Indeed comparison with the fixed row
determines the $k$ affected cells by the changes in their counts.
Each has at most $\beta N$ possible positions for its auxiliary one. This bound
also applies to the empty word.

Fix at most $2^{r'}$ representative receivers and expose their words.
Expose the remaining rows in turn. At each step the conditional
probability of a good row avoiding both the representative words and
the empty word is at least
\begin{equation*}
        (ds)^k/512-(2^{r'}+1)(4d\beta)^k\Ge (ds)^k/1024.
\end{equation*}
Here $2^{r'}=2^{-20}(s/\beta)^k$. At least $N/40$ rows remain.
Their number of successes dominates a binomial variable of mean at least
$4s^kN$ since $d=2^{20}$. For each trial compare a fresh uniform
random number with the conditional success probability. Comparing the
same numbers with the fixed lower bound gives the binomial experiment.
By Lemma~\ref{lem:tails} the lower tail costs
$\exp(-\Omega(Ns^k))$.

There are at most $N^{2^{r'}+1}$ choices of representatives. Since
$2^{r'}\Le N^{1/8}$ and $s$ is at least an inverse power of $\log N$,
a union bound gives the stated error. We can now take one representative
for every word of multiplicity greater than $2^{-r'}N$.
\end{proof}

\subsection{From small cells to individual names}

\begin{proposition}\label{prop:batches}
Under \eqref{eq:bitbounds}, Algorithm~\ref{alg:batches} returns at
least $\eta N$ individually named vertices except with probability
at most $\exp(-\Omega(N^{2/3}))$.
\end{proposition}

\begin{proof}
A stage starting at $h_i=40+i$ doubles $h$ and then decreases it by
one at a time. The doubling uses $k=2$ in Lemma~\ref{lem:renew}
with target $s^2N$. Each decrease uses $k=1$ with target $2sN$.
The last added cell is at most the target size,
so the batch satisfies \eqref{eq:batch} whenever the supply suffices.

Write $r_i$ for the value of $r$ at the start of stage $i$. A nonfinal
stage has $h_i-1$ decreases. Its loss from $2r_i$ is at most
$2h_i+20+(h_i-1)(2h_i+20)\Le4h_i^2$. Thus
\begin{equation*}
    r_{i+1}\Ge2r_i-4h_i^2,\qquad
    r_i\Ge2^i\left(r_0-\sum_{l\Ge0}4(40+l)^2\,2^{-l-1}\right)
       >9000\cdot2^i .
\end{equation*}
Only $O(1+\log\log N)$ stages are needed to reach
$\lfloor(\log N)/16\rfloor$ on doubling. The exponents $r$ never
exceed $(\log N)/8$. The same lower bound at the end of a nonfinal
stage gives $r\Ge h+1$ throughout. The last stage returns to $h_0$,
losing only $O((1+\log\log N)^2)$ from its peak $r$. Thus for large
$N$ the last batch has at least $2^{-40}N$ points and no cell larger
than $N^{1-1/32}$.

By a geometric sum the batches in a nonfinal stage use at most
$8\cdot 2^{-h_i}N$ points. The final stage uses at most
$8\cdot2^{-40}N$ more. Altogether fewer than $N/64$ senders retire,
leaving at least $N/32$ receivers throughout. This verifies the
hypotheses of Lemma~\ref{lem:renew} for large $N$. Sum its conditional
failure bounds over the sends.

For the final send take $k=128$ and $s=2^{-40}$. Even after excluding
$127$ cells at least $sN/2$ positions remain for large $N$. The first
expression of \eqref{eq:good-row} is therefore still a lower bound,
now at least $1000\eta$. For any prescribed word the probability of a
good row producing it is at most
\begin{equation*}
                      (4dN^{-1/32})^{128}=O(N^{-4}).
\end{equation*}
Excluding the empty word leaves probability at least $500\eta$.
The same binomial comparison gives at least $5\eta N$ good nonempty
rows except with probability $\exp(-\Omega(N))$.

If fewer than $\eta N$ names result, at least $4\eta N$ of these good
rows share their word with another row. In each repeated class pair
good rows disjointly, using a partner from the class if just one is
good. At least a third of the good rows in repeated classes can thus
serve as first members of disjoint ordered pairs. Take
$a=\lceil\eta N\rceil$ such pairs. For fixed pairs, reveal the second
rows and then each first row in turn. The chance that every first
row is good and agrees with its partner is at most $(O(N^{-4}))^a$.
The $N^{2a}$ choices leave a negligible contribution to the claimed
error.
\end{proof}

\Needspace{12\baselineskip}
\section{Independent marks from degree parities}\label{sec:selection}

We now assume independent edges with probabilities
\begin{equation}\label{eq:independent}
                   D/n\Le p_e\Le 1-D/n.
\end{equation}
Throughout this section $D$ is a sufficiently large absolute constant.
We increase its required lower bound finitely many times. The procedure
will use neither $D$ nor the probabilities.

\subsection{Two splits}

First split the vertices by degree parity. Within each side use only
its induced graph to obtain the names. Thus we can still use the edges
between sides to give the other vertices individual colors. There is
one complication. Even after fixing the induced graphs, the crossing
edges have prescribed degree parities. We will keep a tree of hidden
fair bits to meet these constraints. The same argument inside each
side gives the conditional probabilities needed for the batches.

\begin{algorithm}[!htbp]
\caption{Naming vertices on two sides}\label{alg:name}
\Fn{\FSelect{$G$}}{
  $V_i\gets\{x:\deg_G(x)\equiv i\bmod 2\}$ for $i=0,1$\;
  \lIf{$\min(|V_0|,|V_1|)<n/4$}{\KwRet{$\bot$}}
  \For{$i=0,1$}{
    $S\gets V_i$, $N\gets|S|$\;
    $(A,B)\gets$ the even and odd degree classes of $G[S]$\;
    \lIf{$\min(|A|,|B|)<N/10$}{\KwRet{$\bot$}}
    Partition $B$ by increasing degree in $G[B]$\;
    \lIf{a cell exceeds $2^{-r_0}N$}{\KwRet{$\bot$}}
    $B_0\gets$ the shortest prefix of cells reaching $N/32$ points\;
    Partition $A$ by increasing number of neighbors in $B_0$\;
    \lIf{a cell exceeds $2^{-r_0}N$}{\KwRet{$\bot$}}
    $R\gets$ the shortest prefix of these cells reaching $N/32$ points\;
    $W\gets A\setminus R$, $P\gets$ the remaining ordered cells of $A$\;
    $K_i\gets$ \FBatch{$W,P,N$}\;
    \lIf{$K_i=\bot$}{\KwRet{$\bot$}}
  }
  $K\gets K_0$ followed by $K_1$, \quad $J\gets G[V(G)\setminus K]$\;
  \ForEach{$x\in V(J)$}{
    $P(x)\gets$ rank of the side of $x$ and the list of its neighbors' names in $K$\;
  }
  \KwRet{$(K,J,P)$}\;
}
\end{algorithm}

In Algorithm~\ref{alg:name} both prefixes consist of whole cells.
Writing $B_1=B\setminus B_0$, the tests imply
$|B_1|,|W|\Ge N/16$, since $1/10-1/32-2^{-r_0}>1/16$.
The last ranking is made jointly for all remaining vertices by side
and then by the sorted word of names, ordered as in Lemma~\ref{lem:lists}.
The output and all reasons for declining are invariant. Each split or
degree ranking takes linear time. By Lemma~\ref{lem:batchwork} the
whole procedure costs $O(n+m)$ even on decline.

\begin{lemma}\label{lem:parities}
The chance that any of the two outer or four inner classes is too
small is $\exp(-\Omega(n))$.
\end{lemma}

\begin{proof}
Consider either all pairs on a fixed set of $s\Ge n/4$ vertices or
the crossing pairs of a fixed split of $s=n$ vertices with both sides
of size at least $n/4$. For a set $U$ of the $s$ vertices write
$\delta U$ for the allowed pairs across its cut. Then
\begin{equation*}
                 |\delta U|\Ge(n/8)\min(|U|,s-|U|).
\end{equation*}
In the bipartite case let $x,y$ be the proportions of the two sides
in $U$. The fraction of crossing pairs in the cut is
$x+y-2xy\Ge\min(x+y,2-x-y)/2$. Multiply by the product of the side sizes.

Expand the indicator of a prescribed vector of degree parities as a
product of factors $(1\pm(-1)^{\deg})/2$. In the term indexed by $U$
only pairs in $\delta U$ contribute random signs. Each has absolute
mean $|1-2p_e|\Le e^{-2D/n}$. Summing by the smaller side of the cut
gives a probability of at most
\begin{equation}\label{eq:parity-atom}
    2^{-s}\sum_{U\subseteq[s]} e^{-2D|\delta U|/n}
      \Le 2^{1-s}(1+e^{-D/4})^s\Le 2^{1-s}\exp(s e^{-D/4}).
\end{equation}

For $\alpha<1/2$ positive, at most $2\exp(sH(\alpha))$ binary vectors
have a class of size at most $\alpha s$, where
$H(\alpha)=-\alpha\ln\alpha-(1-\alpha)\ln(1-\alpha)<\ln 2$.
This follows by summing the binomial probabilities at parameter
$\alpha$. Take $s=n$ and $\alpha=1/4$ for the outer split.

For each fixed candidate split of the required sizes, the same
argument at $\alpha=1/10$ bounds the probability of an internal
failure by $e^{-cn}$ for a fixed $c>0$ and all large $D$. Given both
induced graphs, realizing this split prescribes the vector of crossing
parities, of probability at most \eqref{eq:parity-atom} with $s=n$.
Multiply and sum over at most $2^n$ splits. Taking $e^{-D/4}<c/2$
proves the result.
\end{proof}

\subsection{Completing prescribed parities}

For the analysis we use two independent sources of bits, one to supply
\eqref{eq:bitbounds}, the other to meet parity requirements.
Fix $\epsilon>0$ and $d'\Ge0$, take $a\Ge(10+4\ln 3)/\epsilon^2$
and require $D>4(d'+a)$. For $n/4\Le s\Le n$, sample an auxiliary
bit of mean $d'/s$ at each pair. Independently include each pair in
a mask with probability $a/s$. Sample a fair bit at each masked pair
and use zero elsewhere for this second bit. All trials are independent.

Let $q$ be the probability that the sum of the two bits is odd.
Then $q\Le(d'+a)/s\Le D/n$. At each pair $e$ sample one further
independent bit of mean $(p_e-q)/(1-2q)$, a number in $[0,1]$ for
all large $n$. Include $e$ if the three bits sum to one modulo two.
This realizes \eqref{eq:independent}.

With probability at least $1-e^{-10s}$ the mask contains a pair
between every two disjoint sets of size at least $\epsilon s$.
Indeed the error is at most $3^n e^{-a\epsilon^2s}$. On this event,
between disjoint sets of size at least $4\epsilon s$ each, the bipartite
mask has a tree missing fewer than $\epsilon s$ vertices on either side.
If no component meets the first side in at least $\epsilon s$ vertices,
accumulate components until they first meet this threshold. They meet
fewer than $2\epsilon s$ vertices there. Both this group and the
remainder must contain all but fewer than $\epsilon s$ vertices of
the opposite side, an impossibility. A component meeting the threshold
on the first side meets it on the other as well, hence has the required
coverage. Take a spanning tree in this component.

\begin{lemma}\label{lem:treerows}
Prescribe only the degree parity of each vertex. Using only exposed
data, reserve the fair bits of a tree in the mask and disjoint rows
of independent auxiliary bits, one row per chosen exterior vertex, each
ending at tree vertices. Expose all other bits. For every conditioning
of positive probability the rows are independent, each conditioned
only on its own prescribed parity.
\end{lemma}

\begin{proof}
Each row must meet its exterior parity. Once these parities hold,
the residual requirements on the tree sum to zero
modulo two, since the total parity is even. Successively removing
leaves forces all tree bits uniquely. For every admissible collection
of rows the completion probability is
two to the negative number of tree edges. The remaining weight factors
by row.
\end{proof}

\subsection{Getting names on both sides}

\begin{proposition}\label{prop:names}
Under \eqref{eq:independent}, Algorithm~\ref{alg:name} returns ordered
sets $K_i\subseteq V_i$ of size at least $\eta n/4$ each, except on
a negligible event.
\end{proposition}

\begin{proof}
We first rule out large degree cells and missing trees by bounds strong
enough to sum over possible sides. We then analyze the batches only
on the sides actually selected.

\emph{Uniform size bounds.}
Fix a candidate side $S$ of size $N\Ge n/4$. For any fixed choices of
$A,B,B_0$ in the required size ranges, an oversized degree cell
contains a set $T$ of $\lceil 2^{-r_0}N\rceil$ vertices having the same
prescribed degree. For $T\subseteq B$ leave just the entries between
$T$ and $B\setminus T$ unexposed, fixing even the edges within $T$.
For $T\subseteq A$ leave just those between $T$ and $B_0$.
Here we do not condition on these choices being the ones selected.

The increments on the rows of $T$ are independent. Each uses at least
$N/32$ entries, with variance at least $D/(2n)$ per entry.
By Lemma~\ref{lem:tails} the probability of the prescribed degree on
a row is at most $c/\sqrt D$ for an absolute $c$. Choose the test,
the sets $A,B_0,T$ and the degree. Since $B=S\setminus A$, summing
over these choices gives an error of at most
\begin{equation*}
      2(N+1)8^N(c/\sqrt D)^{2^{-r_0}N}\Le e^{-10N}
\end{equation*}
for sufficiently large absolute $D$.

Use the layer construction with $s=N$, $\epsilon=1/512$ and $d'=d$
from \eqref{eq:naming-constants}. Except with probability $e^{-10N}$,
the mask between $R$ and $B_1$ contains a tree as above whenever
the sizes pass. Both error estimates can be summed over all $2^n$
candidate sides since $N\Ge n/4$. Formally, for each fixed side we
can sample its auxiliary bits conditionally on its induced graph.
Only the bits for a selected side need to be used in the next step.

\emph{Conditional law for the sends.}
Given the outer parity vector and the internal parity vector of the
chosen $S$, the law inside $S$ is the original law there conditioned
only on the internal vector. Indeed its entire contribution to the
outer vector is then fixed. The same applies to the auxiliary bits.
Expose $G[B]$, then the edges from $A$ to $B_0$, and the mask between
$R$ and $B_1$. This determines the two prefixes, $W$ and its starting
colors. On the local size and mask events, choose a tree using just that mask.
Let $L'$ be its vertices in $B_1$, so $|L'|\Ge N/64$.
Do not condition on the simultaneous events from the first step.

Now fix all remaining data except the $d/N$ auxiliary bits inside $W$,
the same layer between $W$ and $L'$, and the fair bits on the tree.
Before any parity constraints each auxiliary row from $W$ to $L'$ has
both parities with probabilities between $1/3$ and $2/3$, since its
parity bias is at most $e^{-d/32}$. For each assignment of these bits
inside $W$, Lemma~\ref{lem:treerows} gives the weight of that assignment
up to a common factor. It is the product of its independent bit
probabilities times the product of the required row parity probabilities.

Changing one auxiliary bit inside $W$ changes just two row requirements.
Its conditional odds thus differ from its original odds by a factor in
$[1/4,4]$. This gives \eqref{eq:bitbounds} even given all
other auxiliary bits inside $W$. Apply Proposition~\ref{prop:batches}
conditionally and average over the actual history without summing over
candidate sides. Lemma~\ref{lem:parities} handles class sizes.
The total error is negligible.
\end{proof}

\subsection{Four independent samples for the proof}

\begin{definition}\label{def:marks}
On a fixed graph $J$ of order at most $n$ take four sets of vertices
$M_1,M_2,M_3,M_4$. All membership trials are independent with
probability $0.99$. A coloring \emph{respects the marks} if every
vertex in their union has a singleton color.
\end{definition}

A color need not say which set supplied a mark. The algorithm never
samples these sets. We use a property that holds for \emph{every}
coloring respecting them. The exponent $L=b^{j+3}$ leaves room for
collisions among the names.

\begin{proposition}\label{prop:transfer}
Fix a property of a colored graph, possibly depending on $n$.
Suppose that for all large $n$ and each $J$ of order at most $n$ it
holds simultaneously for all colorings respecting the marks of
Definition~\ref{def:marks}, except with probability at most $e^{-cL}$
for a common $c>0$. Under \eqref{eq:independent}, outside a negligible
event Algorithm~\ref{alg:name} succeeds and its output has this property.
\end{proposition}

\begin{proof}
Use a fresh representation of the edge law with $s=n$,
$\epsilon=\eta/100$ and $d'=\lceil4000/\eta\rceil$. The earlier
representation was only needed to bound the probability of a decline.
Expose the outer parities and the induced graphs on the two sides.
This determines the names, which on success satisfy
$|K_i|\Ge\eta n/4$. Expose the mask between $K_0$ and $K_1$.
Except for an event of unconditional probability at most $e^{-10n}$,
there is a tree as above meeting each $K_i$ in a set $L_i$ of size
at least $\eta n/8$. Choose the tree using only this mask and the
already exposed data.

Fix the remaining entries, including $J$, except for the fair bits on
the tree and the $d'/n$ auxiliary bits from each $x\in V_i\setminus K_i$
to $L_{1-i}$. These rows are disjoint and only the outer parities
constrain them. By Lemma~\ref{lem:treerows} they are independent,
each conditioned on its own parity. As above, each required parity
has probability at least $1/3$ before conditioning.

Call a row good when it has at least twelve auxiliary ones. The mean
number before conditioning is at least $500$. By Lemma~\ref{lem:tails},
\begin{equation*}
 \Pr(\text{row is bad}\mid\text{required parity})
   \Le 3\Pr\bigl(\operatorname{Bin}(|L_{1-i}|,d'/n)<12\bigr)
   \Le 3e^{-500/8}<10^{-8}.
\end{equation*}
The union of the four marks has membership probability $1-10^{-8}$ at each
vertex. Couple it into the set of good rows by independently augmenting
membership at each vertex to the required probability of goodness.
Then sample the row given the resulting good or bad outcome.

If a good row shares its initial color with another row, they are on
the same side and agree on all the reserved columns. Given the other
row, the required auxiliary pattern is fixed. Its probability, with the
goodness requirement, is at most $3(d'/n)^{12}$. Here we use the row
law before conditioning on any marks. Put $l=b^{j+1}$. If more than
$l$ good rows collide, the pairing argument of
Proposition~\ref{prop:batches} gives $a=\lceil l/3\rceil$ disjoint
ordered pairs, each with a good first row. Their probability, including
the choice of pairs, is at most
\begin{equation*}
                 n^{2a}\bigl(3(d'/n)^{12}\bigr)^a
                        =\exp(-\Omega(l\ln n)).
\end{equation*}

For each fixed set of at most $l$ vertices, erase the four marks there.
This gives the law of the independent samples conditioned on four
misses at each of these vertices. Requiring the property simultaneously
after every such erasure costs a factor of at most $n^{2l}100^{4l}$
in the failure bound. Since $l\ln n=O(b^{j+2})=o(L)$, the error is
still negligible. In particular we may erase the actual collision set.
All remaining marks have singleton colors and the property holds for
the actual coloring. We have used no independence after selecting the
collision set. Combine with Proposition~\ref{prop:names}.
\end{proof}

\Needspace{12\baselineskip}
\section{Two operations on color classes}\label{sec:blocks}

We now have names for many vertices, but the graph induced by the
others may still be dense. Consider a complete bipartite graph whose
two parts are color classes. Every entry between the parts can be
recovered from the colors alone. We can therefore delete all those
edges for purposes of ordering the vertices. If just a few entries
are missing, we would like to keep track of the missing entries.
This is the idea of the disparity graph of \citet[Definition~1.10]{AKM25}.
Algorithm~\ref{alg:blocks} uses two operations, one to control degrees
and one to control components.

\subsection{Counting after a change of blocks}

We use symmetric zero-one matrices given by their lists of ones.
A diagonal one counts once in a row and has no effect on connectivity.
For a matrix $J$ let $N_J(x)$ be the support of row $x$, and let
$d_J(x)=|N_J(x)|$. For an ordered partition $Q$ write $Q(x)$ for the
cell containing $x$. In one counting round we rank the old color and
the multiset of colors in $N_J(x)$, as in Section~\ref{sec:compare}.
Write $Q^+$ and $Q^{++}$ for the results of one and two rounds on
the specified matrix. Refinement allows equality.

Two matrices differ by \emph{block changes on $Q$} if their entries
differ by a constant bit modulo two on each pair of cells. A block
within one cell includes the entire diagonal. In the next two
operations the choice of each change is invariant under isomorphisms
preserving the ordered colors. Thus an order canonizing the new
matrix with the retained colors also canonizes the original one.
When comparing refinements we use only equality of colors.

\begin{lemma}\label{lem:simulation}
A round preserves refinement. For matrices differing by block changes
on $Q$, a round from any finer partition induces the same equivalence
relation on both matrices.
\end{lemma}

\begin{proof}
Counts add over disjoint cells. For vertices of the same old color,
changing a block replaces the count $d$ into a cell $C$ by $|C|-d$,
preserving equality of counts.
\end{proof}

Both operations first produce a directed matrix $R$ whose difference
from the symmetric input is constant on each ordered pair of final
cells. To obtain $R^{\rm sym}$ use the direction from the smaller to
the larger final color and copy that entry to both positions. Within
a cell the two directions agree. The resulting change is again
constant on each block.

\begin{algorithm}[!htbp]
\caption{Two changes of blocks, using lists of nonzero entries}\label{alg:blocks}
\Fn{\FThin{$J,Q$}}{
  $Q^+\gets$ \FRefine{$J,Q,1$}, \quad $Q^{++}\gets$ \FRefine{$J,Q^+,1$}\;
  $R\gets J$\;
  \ForEach{column of $R$ and each $Q$ cell with a one in that column}{
    \lIf{at least half its entries are ones}{complement the column on that cell}
  }
  \ForEach{row of $R$ and each $Q^+$ cell with a one in that row}{
    \lIf{at least half its entries are ones}{complement the row on that cell}
  }
  \KwRet{$(R^{\rm sym},Q^{++})$ using the order of $Q^{++}$}\;
}
\BlankLine
\Fn{\FCut{$A,Q,t$}}{
  $Q_t\gets$ \FRefine{$A,Q,t$}, \quad $Q_{5t}\gets$ \FRefine{$A,Q_t,4t$}\;
  $Q_{5t+1}\gets$ \FRefine{$A,Q_{5t},1$}, \quad $R\gets A$\;
  \ForEach{row of $R$ and each $Q_t$ cell with a one in that row}{
    \lIf{at least half its entries are ones}{complement the row on that cell}
  }
  \ForEach{row of $R$ and each $Q_{5t}$ cell with a one in that row}{
    \lIf{all its entries are ones}{clear the row on that cell}
  }
  \KwRet{$(R^{\rm sym},Q_{5t+1})$ using the order of $Q_{5t+1}$}\;
}
\end{algorithm}

\subsection{Controlling degrees}

In \textsc{Thin} write $\operatorname{maj}$ for majority with ties
resolved as one and $\oplus$ for addition modulo two. Before the
symmetrization the two successive matrices are
\begin{equation}\label{eq:thin}
 \begin{aligned}
    R_{xy}&=J_{xy}\oplus\operatorname{maj}_{z\in Q(x)}J_{zy},\\
    R'_{xy}&=R_{xy}\oplus\operatorname{maj}_{z\in Q^+(y)}R_{xz}.
 \end{aligned}
\end{equation}
We write $\textsc{Thin}(J,Q)$ for its matrix output when the retained
colors are understood.

\begin{lemma}\label{lem:thin}
On $u$ points with $h$ ones, \textnormal{\textsc{Thin}} costs $O(u+h)$ and gives
at most $2h$ ones. Its output differs from $J$ by block changes on
$Q^{++}$. The output degree at $x$ is at most
\begin{equation}\label{eq:thin-degree}
              4\max_{y\in Q(x)}|N_J(x)\triangle N_J(y)|.
\end{equation}
\end{lemma}

\begin{proof}
The first bit in \eqref{eq:thin} is determined by $Q(x),Q^+(y)$.
The first change is therefore constant along the part of row $x$
in $Q^+(y)$. Its original count there is known from $Q^{++}(x)$.
Thus the second bit is determined by $Q^{++}(x),Q^+(y)$, proving
the block assertion.

If $R_{xy}=1$, at least half the rows of $Q(x)$ disagree with row $x$
in column $y$. Averaging over those rows bounds the row weight by
twice the maximum in \eqref{eq:thin-degree}. The second change cannot
increase this weight. Two columns of the same $Q^+$ cell have the
same distance in $R$ as in $J$, since the first change applies the
same vector to both. The averaging argument on columns now bounds
the weight of column $x$ in $R'$ by twice the same maximum, using
symmetry of $J$. The degree after symmetrizing is at most the sum
of the two weights.

Bucket the ones by column and row cell for the first change, then
by row and column cell for the second. A part to be complemented
has at most twice as many positions as ones, so we can enumerate it.
Mark existing positions in a temporary array, clearing only touched
entries. Neither change increases the total number of ones.
Symmetrization at most doubles it. The two counting rounds and all
bucket operations cost $O(u+h)$ by Lemma~\ref{lem:lists}.
\end{proof}

\subsection{Controlling components with two snapshots}

For an integer $t\Ge1$, \textsc{Cut} takes snapshots at rounds $t$
and $5t$ on $A$. It complements row segments by the early majorities
and clears segments filled with ones on a late cell. The final colors
determine which segments were cleared.

For instance, let $x,y$ have loops and $xz$ be the only other edge.
Start from one cell and take $t=1$. The vertices $y,z$ both have
degree one. The early majority on their cell in row $y$ is one by
the tie rule, so the first change puts a one at $yz$, joining two
different components in this direction. The next round separates
$y,z$ by their neighbors' degrees. Clearing full late cells removes
this entry.

\begin{lemma}\label{lem:cut}
On $u$ points with $h$ ones, \textnormal{\textsc{Cut}} costs $O(t(u+h))$ and gives
at most $2h$ ones. Its output $E$ differs from $A$ by block changes
on $Q_{5t+1}$. Any constant block of $A$ between $Q_t$ cells vanishes
in $E$. Across any union of starting cells the number of undirected
edges at most doubles.
\end{lemma}

\begin{proof}
The source color at round $t+1$ and target cell at $t$ determine the
early change. Thus the count in a late cell after the change is
determined by the original count there and the early change. The
last colors determine both changes and the direction. Constant blocks
between early cells vanish in both directions at the first change.

Use the buckets of Lemma~\ref{lem:thin}. The first step can only
decrease or preserve the number of ones in each row segment. The
second only clears entries. Across a union of starting cells the
same bounds apply separately in each direction. Symmetrization uses
at most both directed crossing lists to supply the undirected crossing
edges. The rounds cost $O(t(u+h))$ by Lemma~\ref{lem:lists}.
\end{proof}

The following lemma lets us reason about a different matrix $B$,
chosen in the probability analysis. The algorithm knows neither $B$
nor the set $U$ in the statement.

\begin{lemma}\label{lem:join}
Let $A,B$ be symmetric and differ by block changes on the starting
cells of \textnormal{\textsc{Cut}}. Let $U$ be a union of these cells.
For a component $X$ of $B[U]$ of order $s\Le t$, the union of the
components of $E[U]$ meeting $X$ lies in $X$ and at most one other
component of $B[U]$ of order $s$.
\end{lemma}

\begin{proof}
Write $Q_i$ for the colors after $i$ rounds on $A$. Within $U$,
equality of colors at round $i+1$ implies equal $B$ counts to every
$Q_i$ cell in $U$, by Lemma~\ref{lem:simulation}. Consequently
multiplication by $P=I+B[U]$ takes functions constant on $Q_i$ cells
in $U$ to functions constant on the next cells.

\emph{Two equal halves.}
Suppose an edge of $E[U]$ joins $X$ to another component $Y$ of
$B[U]$. Let $u\to v$ be its direction in \textsc{Cut}. Either
endpoint may lie in $X$. Since $B_{uv}=0$, the early change at $u$
on $C=Q_t(v)$ differs from the bit relating $A$ to $B$ there. Thus
$u$ has at least $|C|/2$ neighbors in $C$ in $B$, even at a tie.
On $Q_{5t}(v)$ the changed row is the complement
of the $B$ row. Since its entry at $v$ survived clearing, some point
$v'$ of this late cell is a $B$ neighbor of $u$.

The late colors of $v,v'$ agree. Thus $v$ has a $B$ neighbor $u'$
of the round $5t-1$ color of $u$. The vertices $u,u'$ are in
different components and have equal counts into $C$. Their neighbor
sets in $C$ are disjoint and each contains at least half of $C$.
It follows that $C$ splits exactly in half between $X,Y$, with each
of $u,u'$ adjacent to its entire half.

\emph{Counting the two neighborhoods.}
For the proof only, form the vectors
\begin{equation*}
     w=P^t\mathbf 1_C,\qquad
     q_z=\begin{cases}1/w_z& w_z>0,\\0&w_z=0,\end{cases}
     \qquad \varphi=P^t q.
\end{equation*}
The vectors $w,\varphi$ are constant on $Q_{2t},Q_{3t}$ cells in $U$,
respectively. Since $5t-1\Ge3t+1$, the sums of $\varphi$ over the neighbors
of $u,u'$ in $C$ agree. They are the sums on the two halves of $C$.
For either component $Z=X,Y$, symmetry and the absence of edges to
other components of $B[U]$ give
\begin{equation*}
 \sum_{z\in C\cap Z}\varphi_z
     =\sum_{z\in Z}w_zq_z
     =|\{z\in Z:\operatorname{dist}_{B[U]}(z,C)\Le t\}|.
\end{equation*}
The identity in $P$ lets a walk wait. The last count is $s$ for $X$.
For $Y$ it is at least $\min(|Y|,t+1)$ since the starting half is
nonempty. Equality to $s\Le t$ therefore forces $|Y|=s$.

\emph{Excluding a third component.}
A further edge from either component to a third one would produce
points with equal $Q_{5t}$ colors in the two components it joins,
as for $v,v'$ above. But $w$ is positive throughout $X$ and $Y$ and
zero in the third component. This contradicts constancy on $Q_{2t}$
cells.
\end{proof}

\Needspace{12\baselineskip}
\section{Row differences and component sizes}\label{sec:marks}

Consider an arbitrary fixed graph $J$ on at most $n$ vertices with
the four independent samples of Definition~\ref{def:marks}. The first
two samples control row differences in $J$. They give a reference
matrix $B$ of small maximum degree. The next two samples control
components and boundaries in this fixed matrix. As in the use of
random singleton colors by \citet{AKM25}, the conclusions must hold
for much finer colorings. For linear time we need the sum of the costs
over all components, since charging each at the maximum can be too costly.

Write $\rho=1/100$ for the probability of missing one sample and put
\begin{equation}\label{eq:weights}
     w=n+|E(J)|,\qquad f_a(u)=\exp\bigl(a\log^j(u+2)\bigr)
                      \quad(a>0).
\end{equation}
The functions $f_a$ include the bound $f$ of \eqref{eq:exact}.
For each fixed $a$ they grow as $\exp(o(u))$ when $u\to\infty$ and
$f_a(L^c)=n^{o(1)}$ for any fixed $c>0$ by \eqref{eq:tiny}.
Increasing $a$ absorbs any fixed polynomial factor and any fixed
linear rescaling of the argument. In the bounds below we take only
finitely many such constants, choosing them in reverse order of use.
All probability estimates are uniform over $J$. Take maxima of
nonnegative quantities over empty sets to be zero.

\subsection{The first two samples}

For $x\in V(J)$ write $d_x=d_J(x)$ and
$S_x=\{z\in N_J(x):d_z\Le d_x\}$. Form two auxiliary partitions.
The first, $Q_0$, records $d_x$, $|S_x|$, singleton colors for the
points of $M_1$ and adjacency to each of them. The second, $Q_1$,
records $Q_0^+$ on $J$, singleton colors for $M_2$ and adjacency
to each of its points. Order these cells by any fixed rule using
only $J,M_1,M_2$. Put
\begin{equation}\label{eq:reference}
 z_x=\max_{y\in Q_1(x)}|N_J(x)\triangle N_J(y)|,\qquad
 B=\textsc{Thin}(J,Q_1).
\end{equation}
Thus $B$ is determined before we inspect the last two samples.

\begin{lemma}\label{lem:pool}
Let $(S_x)$ be fixed subsets of a common set, sampled with independent
miss probability $\rho$. Compare sets of equal size, possibly restricting
the candidate pairs in advance, always allowing $x$ itself. If $S_x$
has no sampled point put $Z_x=2|S_x|$. Otherwise let $Z_x$ be the
largest $|S_x\triangle S_y|$ over allowed candidates with the same
sampled intersection. If at most $k_x$ allowed candidates meet $S_x$,
then for $t>0$ and fixed $a>0$,
\begin{equation*}
 \Pr(Z_x\Ge t)\Le
   \mathbf 1_{\{2|S_x|\Ge t\}}\rho^{|S_x|}+k_x\rho^t,\qquad
 \mathbb E\bigl[f_a(Z_x)\bigr]=O_a(1+\sqrt{k_x}).
\end{equation*}
\end{lemma}

\begin{proof}
When the intersection is nonempty, any matching candidate must meet
$S_x$, and its entire symmetric difference must be missed. In the empty
case the assigned value bounds the difference even for disjoint sets.
The probability is at most
$\rho^{t/2}+\min(1,k_x\rho^t)\Le(1+\sqrt{k_x})\rho^{t/2}$.
Sum against $f_a(t)$ at positive integers and include the cost at zero.
\end{proof}

\begin{proposition}\label{prop:disparity}
For every fixed $a>0$, except with probability $e^{-\Omega(L)}$,
\begin{equation}\label{eq:z}
          \max_x z_x\Le2L,\qquad \sum_x f_a(z_x)=O_a(w).
\end{equation}
The maximum degree of $B$ is then at most $8L$. This bound and the
sum bound with degrees replacing $z_x$ hold simultaneously for
\textnormal{\textsc{Thin}} applied to $J$ with any refinement of $Q_1$.
\end{proposition}

\begin{proof}
\emph{Neighbors of no larger degree.}
Apply Lemma~\ref{lem:pool} to $S_x$ with sample $M_1$, requiring
equal degrees and equal sizes. Then $Z_x$ bounds
$|S_x\triangle S_y|$ for all $y\in Q_0(x)$ since the degree thresholds
and sampled intersections agree. Each common neighbor in these sets
has degree at most $d_x$. Thus $k_x\Le d_x^2$, and the lemma gives
$\max_x Z_x\Le L$ with the required probability and
$\mathbb E\bigl[\sum_x f_a(Z_x)\bigr]=O_a(w)$.

For concentration set $h=n^{1/20}$. When the maximum bound holds,
a term with $d_x>h$ costs at most $f_a(L)\Le d_x$ for large $n$.
For $d_x\Le h$ truncate the argument of $f_a$ at $L$. Each term uses
only marks at distance at most three from $x$ in the subgraph induced
by degrees at most $h$. Indeed it uses $S_x$ and the sets $S_y$ of
candidates sharing a neighbor there, all of the same degree as $x$.
Changing one mark therefore changes the truncated sum by at most
$O((1+h)^3 f_a(L))$. By Lemma~\ref{lem:differences} the probability of
an excess of $n$ above its expectation is at most
$\exp(-n^{7/10-o(1)})$. We have proved
\begin{equation}\label{eq:lower-rows}
             \max_x Z_x\Le L,\qquad \sum_x f_a(Z_x)=O_a(w)
\end{equation}
except with probability $e^{-\Omega(L)}$.

\emph{Neighbors of larger degree.}
A single high-degree neighbor might occur in many rows. We first
remove the majority behavior of each cell in these coordinates.
Fix $M_1$ satisfying \eqref{eq:lower-rows} with a sufficiently large
coefficient so that in particular $\sum_x Z_x^2=O(w)$. Put
\begin{equation*}
   R_{xy}=
   \begin{cases}
     J_{xy}\oplus\operatorname{maj}_{u\in Q_0(x)}J_{uy},&d_x>d_y,\\
     0,&d_x\Le d_y .
   \end{cases}
\end{equation*}
The row lengths $a_x$ are at most $2Z_x$ by the averaging argument
of Lemma~\ref{lem:thin} on the lower-degree coordinates. Let
$I_y=\{x:R_{xy}=1\}$ and $h_y=|I_y|$.

If $y,y'$ have the same $Q_1$ color, they have equal counts into each
higher-degree $Q_0$ cell. Hence the majority bits used for the two
columns agree and $h_y=h_{y'}$. Moreover $I_y\triangle I_{y'}$
is exactly their discrepancy on higher-degree coordinates. The original
adjacency to $M_2$ agrees, so $I_y\cap M_2=I_{y'}\cap M_2$.

Apply Lemma~\ref{lem:pool} to the sets $I_y$ sampled by $M_2$.
Call the resulting variables $Y_y$. For the number of candidates
meeting a column we can take $k_y=\sum_{x\in I_y}a_x$. The key bound is
\begin{equation*}
                    \sum_y k_y=\sum_x a_x^2=O(w).
\end{equation*}
Thus $\max_y Y_y\Le L$ with the stated error and the conditional
expectation of $\sum_y f_a(Y_y)$ is $O_a(w)$. On the maximum event
the terms for $h_y>h$ cost at most $h_y$ each, with
$\sum_y h_y=\sum_x a_x=O(w)$.

For the other terms truncate at $L$. A changed bit of $M_2$ directly
affects at most $2L$ columns. Each such column of length at most $h$
can share a row with at most $2Lh$ other columns. Only equal lengths
are compared. Thus the truncated sum changes by at most
$O(L^2(1+h)f_a(L))$. Lemma~\ref{lem:differences} bounds the probability
of an excess of $n$ by $\exp(-n^{9/10-o(1)})$.

Finally $z_x\Le Z_x+Y_x$. Use $f_a(u+v)\Le f_a(2u)+f_a(2v)$,
taking larger coefficients in the earlier estimates. For every finer
partition Lemma~\ref{lem:thin} bounds the degree at $x$ by $4z_x$.
Increasing the earlier coefficients once more gives all the claims
on the same event.
\end{proof}

\subsection{The third sample}

Fix $J,M_1,M_2$, hence the matrix $B$ of \eqref{eq:reference}.
From $Q_1^{++}$ on $J$ form $Q_*$
by giving each point of $M_3$ a singleton color and recording
adjacency in $B$ to each such point. Let
\begin{equation*}
 T=M_3\cup N_B(M_3),\qquad U=V(J)\setminus T,\qquad
 \mathcal C=\{C\in Q_*:C\subseteq T\}.
\end{equation*}
Here $N_B(M_3)$ is the union of the neighborhoods of the marked
vertices. Both $T$ and $U$ are unions of cells. For $x\in U$ write
$b_x$ for the order of its component in $B[U]$, and put $b_x=0$
outside $U$.

\begin{lemma}\label{lem:third}
Fix $a>0$ and assume \eqref{eq:z} with a sufficiently large coefficient
depending on $a$. Every realization of $M_3$ satisfies
\begin{equation}\label{eq:covered}
    \max_{C\in\mathcal C}|C|\Le1+8L,\qquad
    \sum_{C\in\mathcal C}|C| f_a(|C|)=O_a(w).
\end{equation}
Except with probability $e^{-\Omega(L)}$,
\begin{equation}\label{eq:uncovered}
          \max_x b_x\Le L,\qquad \sum_x f_a(b_x)=O_a(n).
\end{equation}
\end{lemma}

\begin{proof}
Assign each nonsingleton cell in $\mathcal C$ to one marked vertex
whose neighborhood contains it. The disjoint cells assigned to $v$
cost at most $d_B(v)f_a(d_B(v))$ together. Apply
Proposition~\ref{prop:disparity} with a larger coefficient and allow
$n f_a(1)$ for singletons.

For \eqref{eq:uncovered} start at $x$ and query its mark. Queue each
newly discovered miss once. Take vertices from the queue in order.
Skip a vertex with a known marked neighbor. Otherwise query fresh
neighbors in a fixed order until a mark is found or none remain.
If $x\in U$, the search reaches every point of its component, though
it may queue other points as well.

After a missed start, each new mark stops work at a different queued
vertex. At least half the queries in every prefix are therefore misses.
If $b_x\Ge r\Ge2$ the search makes at least $r$ queries. Every fresh
choice has miss probability $\rho$ given the history, so
\begin{equation*}
                     \Pr(b_x\Ge r)\Le(2\sqrt{\rho})^r.
\end{equation*}
This gives the maximum bound by summing over $x$, and the expected
sum by $f_a(r)=\exp(o(r))$.

Temporarily assign zero cost to components of order above $L$.
Changing one mark affects membership in $U$ for at most $1+\Delta(B)$
vertices. Each addition or deletion of a vertex affects at most
$1+\Delta(B)$ components before and after the change. Thus the
truncated sum changes by $O((1+\Delta(B))^2 L f_a(L))=n^{o(1)}$,
including the constant cost for vertices outside $U$.
Apply Lemma~\ref{lem:differences} at excess $n$ and remove the
truncation on the maximum event.
\end{proof}

\subsection{The fourth sample}

A cell in $\mathcal C$ is small but may still have many connections
to other cells. For each such cell we find a small set around it
whose boundary becomes homogeneous under counting rounds. Then
\textsc{Cut} will separate this set from all other vertices.

\begin{lemma}\label{lem:boundary}
For each $C\in\mathcal C$ there is a set $W_C\supseteq C$ and an
integer $\lambda_C\Ge|W_C|$ with the following property.
Start with $Q_*$ and give each vertex of $M_4$ a singleton color.
After $\lambda_C$ rounds on $B$ and in every finer partition,
$W_C$ is a union of cells and every block across its boundary is
full or empty.
\end{lemma}

\begin{proof}
We describe a separate exploration for each $C$. Start with $W=C$
and partition $Q_*$, without revealing any fourth marks. An exterior
vertex \emph{splits} an inside cell if it has a positive but nonfull
number of neighbors in the cell. Use a fixed order for choices.
\begin{enumerate}
\item If an unqueried exterior vertex splits an inside cell, query
one such vertex for membership in $M_4$. On a hit give it a singleton
color and split all cells by adjacency to it. On a miss leave the
colors unchanged. Return to step 1.
\item If exterior splitters remain, add all of them to $W$, take one
full counting round and return to step 1.
\item Otherwise take a final counting round and stop.
\end{enumerate}
The set $W$ remains a union of cells. In step 2 the new color identifies
a partial count into an old inside cell and hence identifies the added
vertices. A hit in step 1 can never split a future cell since all
vertices have been separated by adjacency to it. Thus the additions
in step 2 are previously queried misses. At step 3 each exterior
vertex is complete or anticomplete to each inside cell, and its new
color determines which.

Let $r_C$ count the queries. Each hit decreases $|W|$ minus the
number of cells inside $W$ by at least one. This quantity is nonnegative
and grows only on additions, by at most one per point. Each use of
step 2 consumes a previous miss. Thus the search terminates and
\begin{equation}\label{eq:lambda}
                        \lambda_C=|C|+2r_C+2
\end{equation}
bounds both the size of the final set $W_C$ and the number of full
rounds plus hits. Starting instead with all fourth marks individualized,
one full round simulates each hit or full round in the exploration
by Lemma~\ref{lem:simulation}. Indeed any point used on a hit already
has its own color. The asserted boundary condition persists under
further refinement.
\end{proof}

\begin{lemma}\label{lem:fourth}
Fix $a>0$ and any first three samples satisfying $\Delta(B)\Le8L$
and \eqref{eq:covered} of Lemma~\ref{lem:third} for a sufficiently large
coefficient depending on $a$. Except with probability $e^{-\Omega(L)}$,
\eqref{eq:lambda} gives
\begin{equation}\label{eq:fourth}
       \max_{C\in\mathcal C}\lambda_C\Le60L,\qquad
       \sum_{C\in\mathcal C}\lambda_C f_a(\lambda_C)=O_a(w).
\end{equation}
\end{lemma}

\begin{proof}
If $r_C\Ge r\Ge2|C|$, then at least $r/4$ of the first $r$ queries
are misses. Indeed the number of hits is at most $|C|$ plus the
number of misses by the nonnegative quantity in the preceding proof.
Since we query only fresh vertices,
\begin{equation}\label{eq:querytail}
                   \Pr(r_C\Ge r)\Le (2\rho^{1/4})^r .
\end{equation}
The base is less than one. By \eqref{eq:covered} and a union bound all
$r_C\Le20L$ with the required probability, giving the maximum.
When $r_C<2|C|$ use $\lambda_C\Le5|C|+2$. For the rest sum
\eqref{eq:querytail} against the subexponential cost. The expected
cost for $C$ is $O_a(1+|C| f_a(5|C|+2))$. Equation~\eqref{eq:covered}
with a larger coefficient bounds the total expectation.

The explorations use the same $M_4$ and can overlap. To obtain
concentration, put $R=\lceil\sqrt{\ln(n+2)}\rceil$ and $s=60L$.
Charge $s f_a(s)$ if $|C|>R/2$ or $r_C\Ge R$, and charge the actual
cost otherwise. For small cells the expected extra charge is at most
\begin{equation*}
                   n s f_a(s)(2\rho^{1/4})^R=o(n).
\end{equation*}
For large cells use $s f_a(s)\Le f_{a'}(R/2)$ for a sufficiently
large fixed $a'$, since $\log(s+2)/\log(R/2+2)$ stays bounded.
By \eqref{eq:covered} these charges sum to $O_a(w)$ as well.

The charge uses only the first $R$ queries. They lie within
distance $R+1$ of $C$ since every queried point meets $W$ and every
addition to $W$ was previously queried. All other data are fixed.
Since the starting cells are disjoint, one mark can affect the charges of at most
$(2+\Delta(B))^{R+2}=n^{o(1)}$ cells. Each charge is at most
$s f_a(s)=n^{o(1)}$ for large $n$. Lemma~\ref{lem:differences} at
excess $n$ gives error at most $\exp(-n^{1-o(1)})$. On the maximum
event actual costs do not exceed the charges.
\end{proof}

\Needspace{12\baselineskip}
\section{Ordering the remaining components}\label{sec:finish}

We now describe \textsc{Finish} on the graph $J$ and ordered coloring
returned by \textsc{Name}. The algorithm uses only the actual colors.
The auxiliary matrix $B$ and the random samples of the preceding
section enter only the cost analysis.

\subsection{Ordering in phases}

Run three counting rounds on $J$, obtaining a partition $P$, and put
$A=\textsc{Thin}(J,P)$. Keep the colors $P^{++}$. In successive
phases with $t=1,2,4,\ldots$, apply \textsc{Cut} to the active part
of $A$ and remove all components of its output $E$ of order at most
$2t$. Keep the survivors' last colors. Each phase starts with a
restriction of the same matrix $A$. Discard $E$ after ordering the
removed vertices.

\begin{algorithm}[!htbp]
\caption{Ordering the remaining vertices}\label{alg:finish}
\Fn{\FOrderSmall{$E,Q,t$}}{
  Find the connected components of $E$, ignoring loops\;
  \FCheck{the histogram of all component orders}\;
  \ForEach{component $X$ with $|X|\Le 2t$}{
    Color $x\in X$ by $(Q(x),E_{xx})$, using the rank of its cell in $Q$\;
    Order $X$ by \FExact{the colored graph on its off-diagonal edges}\;
    Record $|X|$, the off-diagonal edge count, global colors with loop bits,
    and sorted local edges\;
  }
  \KwRet the selected orders concatenated by increasing record rank\;
}
\BlankLine
\Fn{\FFinish{$J,P$}}{
  \FCheck{$(|V(J)|,|E(J)|)$}\;
  $P\gets$ \FRefine{$J,P,3$}\;
  $(A,Q)\gets$ \FThin{$J,P$}\;
  $t\gets1$, \quad $S\gets$ the empty list\;
  \While{$A$ has vertices}{
    \FCheck{the order of $A$ and its number of ones}\;
    $(E,Q)\gets$ \FCut{$A,Q,t$}\;
    Append \FOrderSmall{$E,Q,t$} to $S$\;
    Restrict $A,Q$ to the remaining vertices and compress colors in order\;
    $t\gets2t$\;
  }
  \KwRet{$S$}\;
}
\end{algorithm}

\begin{lemma}\label{lem:order}
Algorithm~\ref{alg:finish} canonizes the colored graph $J$. Preparation
costs $O(n+|E(J)|)$. A phase starting on $u$ vertices with $h$ active
ones costs at most
\begin{equation}\label{eq:phasecost}
              O(t(u+h))+\sum_{X\ \mathrm{removed}} f(|X|).
\end{equation}
The same bounds apply to the second input up to rejection, with all
sizes taken from the first input.
\end{lemma}

\begin{proof}
For each component to be removed, encode the diagonal bit at each
vertex together with its current global color. Call \textsc{Exact}
on the component with these vertex colors and the off-diagonal edges.
Its record starts with the component order and off-diagonal edge
count. It continues with the original colors and diagonal bits in
the local order, followed by the sorted off-diagonal endpoint pairs
in that numbering. The record uses the global ranks from before the
local compression of Lemma~\ref{lem:exact}. Rank all records by
Lemma~\ref{lem:lists}. Components with identical records can be
concatenated in either order since they have identical labeled data
and no entries of $E$ join distinct components.

At each phase the removed set is invariant. Suppose recursively that
the order returned on the survivors preserves their labeled restriction
of $A$ and their starting colors on isomorphic inputs. The order
preserves the last colors of the current phase since rank compression
is injective on the surviving colors. Thus it also preserves $E$ on
the survivors, because the change is invariant and constant on those
blocks. Together with the removed components the whole labeled $E$
and all last colors agree, since the crossing blocks of $E$ are zero.
By Lemma~\ref{lem:cut} undoing the block changes therefore gives the
same labeled $A$ and the same starting colors of the phase. This
induction terminates as soon as $2t\Ge u$. Lemma~\ref{lem:thin} gives
the same conclusion for the original $J$ and its colors.

The initial rounds and \textsc{Thin} have the claimed cost.
Lemma~\ref{lem:cut} bounds the size of $E$ and the cost of computing it.
Components and the histogram of their orders take $O(u+h)$ work.
All local sorting is included in $f(|X|)$ and the combined record
length is $O(u+h)$. Rebuild the restricted lists and compress colors
by counting passes on the current domain. This gives the next order
and number of ones before its phase starts. The histogram determines
how many vertices remain, so both runs reach the same next phase
unless a test rejects. Checking the initial sizes, the phase
sizes before refinement and the histogram before the local calls
gives \eqref{eq:phasecost} for the second input too.
\end{proof}

\begin{lemma}\label{lem:simulate}
At any point during the phases the active colors refine the restriction
of the colors obtained by running the same cumulative number of
counting rounds on all of $A$ from $P^{++}$.
\end{lemma}

\begin{proof}
At a removal every surviving cell has constant adjacency in $A$ to
each removed vertex. Indeed $E$ is zero across the boundary and the
change is constant on last colors. Further restrictions and splits
preserve this assertion for every earlier removal. Inductively, for
each color on the full graph its active part is a union of current
cells and the contribution from removed vertices is fixed within each
current cell. Thus the next active counts determine the full counts
within each such cell.
\end{proof}

\subsection{How much work remains}

\begin{lemma}\label{lem:active}
Fix $a>0$ and any $J$ on at most $n$ vertices. With probability at
least $1-e^{-\Omega(L)}$ in Definition~\ref{def:marks}, the following
holds simultaneously for every initial coloring respecting the marks
and every phase. The set $V_t$ remaining after the phase of parameter
$t$ satisfies
\begin{equation}\label{eq:active}
           \sum_{x\in V_t}(1+d_A(x))\Le K_a w/f_a(t)
\end{equation}
for a constant $K_a$, with $w,f_a$ as in \eqref{eq:weights} and
degrees in the original $A$.
\end{lemma}

\begin{proof}
\emph{Comparing the actual and auxiliary colors.}
After two rounds the actual colors refine $Q_0$ of
Section~\ref{sec:marks}. Indeed the first gives degrees, the second
counts neighbors of no larger degree, and every mark already has its
own name. The third gives $P$ refining $Q_1$. The two rounds of
\textsc{Thin} give $P^{++}$ refining $Q_1^{++}$. The first round had
already recorded adjacency in $J$ to each point of $M_3$. Because
$J$ and $B$ differ by block changes on $Q_1^{++}$, we now know this
adjacency in $B$ within each $P^{++}$ cell. Hence $P^{++}$ refines
$Q_*$ and keeps all $M_4$ singletons.

Thus $A,B$ differ by block changes on $P^{++}$.
Proposition~\ref{prop:disparity} and Lemma~\ref{lem:thin} give
\begin{equation}\label{eq:secondsum}
                         \sum_x(1+d_A(x))^2=O(w).
\end{equation}
This holds for all respecting colors with $B$ fixed by $J,M_1,M_2$.

\emph{The vertices that can survive.}
Take $g=f_{8(a+1)}$ and let
$T_t=\bigcup_{C\in\mathcal C:\lambda_C>t} C$.
Apply Lemma~\ref{lem:fourth} with $g$ in \eqref{eq:fourth}.
Choose the coefficient in \eqref{eq:covered} large enough for this
application and for \eqref{eq:uncovered} with $g$. Then choose the
coefficient in \eqref{eq:z} for both Lemma~\ref{lem:third} and
\eqref{eq:secondsum}. Since
$|C|\Le\lambda_C$, outside an event of probability $e^{-\Omega(L)}$
we have for every $t$
\begin{equation}\label{eq:few}
                |\{x:b_x>t\}|+|T_t|=O(w/g(t)).
\end{equation}
The sets $U$ and $T_t$ restrict to unions of active cells.

For $C\in\mathcal C$ with $\lambda_C\Le t$, Lemma~\ref{lem:boundary}
gives a set $W_C$ of order at most $t$ with a homogeneous boundary
after $\lambda_C$ full rounds on $B$ from $Q_*$ with the fourth marks
individualized. The first snapshot of this phase has at least $t$
rounds. By Lemmas~\ref{lem:simulation} and~\ref{lem:simulate} the active
part of $W_C$ is a union of cells at that snapshot, and all blocks
across its boundary in $A$ are constant. Lemma~\ref{lem:cut} clears
them. Thus every component of $E$ meeting this active part leaves.

Consider an active $x\in U$ with $b_x\Le t$. Restricting $B[U]$ to
active points can only shrink its component. By Lemma~\ref{lem:join}
the component of $x$ in $E$ induced on active vertices of $U$ has
order at most $2t$. For any of its vertices to survive, this induced
component must have an edge to $T_t$ in $E$. Indeed a component meeting
$T\setminus T_t$ leaves by the preceding paragraph.

\emph{Counting the crossing edges.}
Each such edge accounts for at most $2t$ vertices. By
Lemma~\ref{lem:cut}, at most twice as many edges cross the cut
at the active part of $T_t$ as in $A$. Thus
\begin{equation*}
  \begin{aligned}
    |V_t|&\Le |\{x:b_x>t\}|+|T_t|+4t\sum_{x\in T_t}d_A(x)\\
         &=O\bigl(w(1+t)g(t)^{-1/2}\bigr)
  \end{aligned}
\end{equation*}
by Cauchy--Schwarz, \eqref{eq:secondsum} and \eqref{eq:few}.
A second application gives
$\sum_{x\in V_t}(1+d_A(x))=O(\sqrt{w|V_t|})$.
The choice of $g$ gives \eqref{eq:active}. No new sample or conditioning
was used for any individual phase.
\end{proof}

\begin{proposition}\label{prop:independent-cost}
Run \textnormal{\textsc{Name}}, followed by \textnormal{\textsc{Finish}}
on success or \textnormal{\textsc{Exact}} on the entire graph on decline.
The result is always canonical, with worst-case time $\exp(O(b^j))$.
Under \eqref{eq:independent} the time including comparison with an
arbitrary target is $O(n+m)$ except on a negligible event.
\end{proposition}

\begin{proof}
On success order $K$ by name and then use Algorithm~\ref{alg:finish}.
The initial colors of $J$ record all adjacency to the ordered set $K$.
Lemma~\ref{lem:order} thus gives canonicity, and on decline
Lemma~\ref{lem:exact} gives it directly. The order and edge count of
the second input are checked as in Algorithm~\ref{alg:comparison}.
A whole-graph call on this input requires one on the first input.

For fixed $J$ consider the deterministic bound in Lemma~\ref{lem:order}
summed over all phases. The first phase costs $O(w)$, since
\textsc{Thin} at most doubles the number of ones and the size limit
is two. For $t\Ge2$ the starting $u+h$ is at most the weight left at
$t/2$ in Lemma~\ref{lem:active}. The component calls cost at most
$u f(2t)$ together. Choose $a$ large enough that
\begin{equation*}
                  \sum_{t=2,4,8,\ldots}
                 \frac{t+f(2t)}{f_a(t/2)}<\infty.
\end{equation*}
Such an $a$ exists by the common exponent $j$ in \eqref{eq:exact}
and \eqref{eq:weights}. Hence the summed bound is $O(w)$ simultaneously
for all respecting colors except with probability $e^{-\Omega(L)}$.
Apply Proposition~\ref{prop:transfer} to this property of the colored
$J$. Since $w\Le n+m$ and \textsc{Name} takes linear time, this proves
the time claim including the second input.

Finally the number of phases is at most $1+\lceil\log n\rceil$ and
their parameters are $O(n)$. There are at most $n$ calls on components.
Use \eqref{eq:exact} also on a decline to obtain the worst-case bound.
\end{proof}

\Needspace{14\baselineskip}
\section{Running time in both models}\label{sec:time}

Return to the original inputs of Algorithm~\ref{alg:comparison}.
Write $T(G)=\sup_H T(G,H)$ and $m=|E(G)|$, even when the algorithm
uses the complement of $G$.

\subsection{An estimate in terms of the observed size}

The two-round test is invariant. If it succeeds, the distinct colors
give a canonical order. Otherwise the edge count determines the
orientation. The kernel tests are invariant by Proposition~\ref{prop:kernel}.
Upon a decline, Proposition~\ref{prop:independent-cost} gives a
canonical order either by naming and ordering components or by a
whole-graph exact call. All these correctness assertions are
deterministic. Section~\ref{sec:compare} now shows that the algorithm
always gives the specified outputs, including the output for $G$ on
rejection. No procedure uses the probabilities or $F$.

The preliminary work and the kernel trial cost $O(n+m)$.
Proposition~\ref{prop:independent-cost} bounds the remaining work
for every input. Hence
\begin{equation}\label{eq:worst}
                      T(G)\Le\exp(O(b^j)).
\end{equation}

\begin{proposition}\label{prop:excess}
There are absolute constants $K,D$ for which the following bounds
hold uniformly under $\mathcal G(n,p)$ for all $p\in[0,1]$ and
under independent edges satisfying \eqref{eq:independent}.
For each fixed $a>0$, writing $x_+=\max(x,0)$, we have
\begin{align}
 \Pr\bigl[T(G)>K(n+m)\bigr]
       &\Le\exp(-\Omega(b^{j+2})),\label{eq:exception}\\
 \mathbb E\bigl[{(T(G)-K(n+m))}_+^a\bigr]&=o(1).
       \label{eq:excess}
\end{align}
\end{proposition}

\begin{proof}
First suppose \eqref{eq:independent} holds with $D$ as large as
required for Proposition~\ref{prop:independent-cost}. Consider the
procedure starting with \textsc{Name} on $G$ whether or not the
algorithm reaches it. Apply the same estimate separately to the
complement, whose independent edge probabilities $1-p_e$ still satisfy
\eqref{eq:independent}. A union bound covers the choice made on the
actual graph. There is no conditioning on a kernel decline or on
the choice of orientation. The chosen graph has at most $m$ edges.

It remains to handle the homogeneous law with
$\min(p,1-p)<D/n$. Work first in the fixed orientation with parameter
$\min(p,1-p)$. Proposition~\ref{prop:sparse} gives a negligible chance
of a kernel decline. The mean number of edges in that orientation is
$O(n)$. The probability that at least half the possible pairs occur
is at most $\exp(-\Omega(n^2))$ by Lemma~\ref{lem:tails}. Except on
this event the algorithm uses the specified orientation whenever the
two-round test fails.

All time estimates apply to the worst presentation and simultaneously
to every target. A comparison stopping at a discrepant test has
already been charged to the preceding work. The cost on $H$ after
each successful check is bounded using the corresponding sizes on
$G$. This gives \eqref{eq:exception} with an absolute $K$.
The positive part in \eqref{eq:excess} vanishes outside the event of
\eqref{eq:exception}. By \eqref{eq:worst} its $a$-th moment is at most
$\exp(O_a(b^j)-\Omega(b^{j+2}))=o(1)$.
\end{proof}

\begin{proof}[Proof of Theorems~\ref{thm:main} and~\ref{thm:template}]
In either range of Proposition~\ref{prop:excess} put
$\mu=\mathbb E\bigl[m\bigr]$. Taking $a=1$ in \eqref{eq:excess} gives
$\mathbb E\bigl[T(G)\bigr]\Le K(n+\mu)+o(1)$. Independence gives
\begin{equation*}
          \mathbb E\bigl[2^m\bigr]=\prod_e(1+p_e)
                 \Le e^\mu\Le 2^{2\mu}.
\end{equation*}
Thus $\Pr(m>n+2\mu)\Le2^{-n}$. Otherwise $n+m\Le 2(n+\mu)$, so
\begin{equation*}
 \Pr\bigl[T(G)>2K(n+\mu)\bigr]
     \Le 2^{-n}+\exp(-\Omega(b^{j+2}))
     \Le \exp\bigl(-(\log n)^4\bigr)
\end{equation*}
for all sufficiently large $n$, since $b\Ge\log n$ and $j\Ge3$.
By \eqref{eq:exception} the last bound holds also with the observed
edge count. Use \eqref{eq:worst} to enlarge the constant for the
remaining finitely many orders.

Under $\mathcal G(n,p)$ we have $\mu=p\binom n2$. Under
$\mathcal G_F(p)$ the probabilities are $p$ on the edges of $F$
and $1-p$ on its nonedges. They satisfy \eqref{eq:independent}
in the stated interval and give exactly \eqref{eq:template}. This proves
both theorems with a common constant $C$.
\end{proof}

In particular, fix $c>0$ and take $0\Le p\Le c/n$ in the homogeneous
model. Since $\Pr(m>(c+1)n)\Le 2^{-n}$ by the same bound on
$\mathbb E\bigl[2^m\bigr]$, splitting according to this event in
\eqref{eq:worst} and \eqref{eq:excess} gives, uniformly and for each
fixed $a>0$,
\begin{equation*}
       \mathbb E_{G\sim\mathcal G(n,p)}
                 \bigl[{(T(G)-K(c+2)n)}_+^a\bigr]=o(1).
\end{equation*}
For $p=\Theta(1/n)$ even the decision time is optimal in expectation
by Proposition~\ref{prop:lower}.

\subsection{Sampling a prescribed number of pairs}

\begin{corollary}\label{cor:fixed}
For a uniform graph with $k$ edges the expected time is $O(n+k)$
uniformly in $k$. More generally, for $n\Ge2$ order all possible
pairs uniformly at random. For a fixed graph $F$ let $G_k$ contain the
edges of $F$ among the first $k$ pairs and the nonedges of $F$ among
the remaining pairs. Put $m_k=|E(G_k)|$.
Allow all $k$ for $F=K_n$ and otherwise take
$D/n\Le k/\binom n2\Le1-D/n$. For the same $K$ and each fixed $a>0$,
\begin{equation*}
        \mathbb E\biggl[\max_k
                  {(T(G_k)-K(n+m_k))}_+^a\biggr]=o(1),
\end{equation*}
with zero for an empty maximum. For each allowed $k$ the expected
time is $O(n+\mathbb E\bigl[m_k\bigr])$. The explicit tail holds for mean or
observed size after increasing the constant.
\end{corollary}

\begin{proof}
Select each pair independently with probability $p=k/\binom n2$.
Include the selected edges of $F$ and the unselected nonedges of $F$.
This gives $\mathcal G_F(p)$. The ratio of successive binomial masses
shows that $k$ is a mode of the number of selected pairs, also true
directly at both endpoints. Its probability is at least
$1/(\binom n2+1)$. Conditioning on this number gives the law of $G_k$
and increases the tail of \eqref{eq:exception} by at most a quadratic
factor. The mean edge count is unchanged since each pair still has
selection probability $p$. The same factor therefore applies to the bound
$\Pr(m>n+2\mu)\Le 2^{-n}$.

A union bound over the allowed $k$ costs another quadratic factor.
These factors preserve the explicit tail for large $n$. Multiplying
the exceptional probability by the $a$-th power of \eqref{eq:worst}
still gives $o(1)$. Take $a=1$ for the expectations and use $m_k=k$
for $F=K_n$.
\end{proof}

The maximum concerns separate runs at the different values of $k$.
It gives no time bound for updating a labeling after an edge changes.

\clearpage
\section{Experiments with binomial random graphs}\label{sec:experiments}

We sampled 30 independent graphs $G\sim\mathcal G(n,c/n)$ for each
$c\in\{0.5,1,3,6\}$ and each power of two $n$ from $2^{10}$ to $2^{18}$.
We paired each $G$ with a uniformly relabeled copy $H$ to rule out early rejection and
shuffled the two edge lists independently. We timed reading and checking
both lists, constructing a canonical copy of $G$ and its labeling, and
finding and verifying an isomorphism to $H$.

The Julia prototype tests the sparse procedure with finite cutoffs.
If \textsc{Kernel} declines, it refines selected whole color classes
and propagates singleton names. It uses comparison sorting for some
records and individualization and refinement for exact search.
The timings cover only the binomial model and omit the procedures of
Sections~\ref{sec:batches}--\ref{sec:finish} and Lemma~\ref{lem:exact}.
Figure~\ref{fig:runtime} gives wall times after warmup on one thread
of an AMD Ryzen 9 9950X3D (Julia~1.13.5).

\begin{figure}[ht]
\centering
\includegraphics[width=.66\linewidth]{figures/runtime.pdf}
\caption{Mean time per call over 30 isomorphic pairs, with three
measurements per pair. Bars show pointwise 95\% bootstrap intervals
from 2,000 resamples of the pairs. The dashed line has slope one.}
\label{fig:runtime}
\end{figure}

At $n=2^{18}$, the mean times for $c=0.5,1,3,6$ were 125, 158, 411 and
545 milliseconds, respectively. Doubling $n$ from $2^{17}$ to $2^{18}$
increased the mean time by a factor of 2.41 for $c=3$ and 1.59 for
$c=6$. In the latter case, \textsc{Kernel} declined on all 30 pairs at
$n=2^{17}$ and succeeded on all 30 at $n=2^{18}$.

\subsection*{Data availability}
\addcontentsline{toc}{subsection}{Data availability}
The Julia prototype, raw timing data, plotting scripts and interactive
demonstration are publicly available at
\url{https://github.com/xuda-ye-math/Graph-Linear}.

\subsection*{Declaration of AI use}
\addcontentsline{toc}{subsection}{Declaration of AI use}
The author used OpenAI Codex to develop the algorithm, draft and
review proofs, write and run experiments, and prepare the manuscript.
The author takes full responsibility for the paper.

\clearpage
\appendix
\section{When do two rounds suffice?}\label{sec:constant}

To extend the two-round bound in Table~\ref{tab:previous} to unequal
probabilities, we delete two vertices as in \citet{CP08} and group
the remaining vertices by degree.

\begin{proposition}\label{prop:constant}
Let the edges be independent with $d/n\Le p_e\Le1-d/n$ for all $e$,
where $d$ exceeds an absolute constant. Starting from one color, the
probability that some two vertices have equal colors after two rounds
is at most
\begin{equation*}
             n^2\exp\bigl(-c\sqrt d\,(\ln d)^{3/2}\bigr)
\end{equation*}
for an absolute $c>0$. If $d\Ge C\ln^2 n/(\ln\ln n)^3$ for large
enough $C$, all colors are distinct whp.
\end{proposition}

\begin{proof}
Delete $x,y$ and split the rest into nearly equal halves. Given both
induced graphs, degrees on one side use disjoint crossing pairs. Each
avoids any prescribed $r=\lfloor\sqrt{d\ln d}/64\rfloor$ integers
with probability at least $d^{-1/8}$.

Each crossing pair independently uses a fair bit with probability
$d/n$ and otherwise a bit of mean $(p_e-d/(2n))/(1-d/n)$. A fixed row
gets at least $k=\lfloor d/8\rfloor$ fair bits with probability at
least $1/2$ by Lemma~\ref{lem:tails}. Fix all but the values of the
first $k$ fair bits in this row. The degree is a translate of
$\operatorname{Bin}(k,1/2)$, whose central mass is at least $1/(4\sqrt k)$
by Chebyshev's inequality and unimodality. For $r$ steps either way
from $\lfloor k/2\rfloor$, successive mass ratios are at least $1-4r/k$.
At least $r$ translated values avoid the set. As $k\Ge d/16$ and
$4r/k\Le1/2$ for large $d$, the avoidance probability is at least
\begin{equation*}
          \frac{r}{8\sqrt k}\exp(-8r^2/k)
              \Ge\frac{r}{8\sqrt k}d^{-1/32}\Ge d^{-1/8}.
\end{equation*}

Put $h=n/(8d^{1/8})$. The mean number avoiding the set on the first
side is at least $n/(3d^{1/8})$. By Lemma~\ref{lem:tails}, except with
probability $\exp(-\Omega(h))$, every set of at most $r$ degree values
misses at least $h$ vertices. Indeed $n^r$ sets of size $r$ suffice
and $r\ln n+\sqrt d\,(\ln d)^{3/2}=o(h)$ since $d\Le n/2$.
Accumulate whole degree classes in increasing order until a group has
at least $h/r$ vertices, then start again. There are at least $r$
complete groups. Otherwise removing the last class of each complete
group leaves fewer than $h$ vertices, including the incomplete group.

Now fix the graph without $x,y$. Equal second colors imply equal
degrees and equal multisets of neighbor degrees. The mutual edge
and common neighbors cancel. A vertex of exposed degree $i$ adjacent
to just one of $x,y$ contributes degree $i+1$ on that side. Hence for
each degree class and by summation for each complete group $B$,
\begin{equation*}
           \sum_{v\in B}
           \bigl(\mathbf 1_{\{xv\in E(G)\}}-
                 \mathbf 1_{\{yv\in E(G)\}}\bigr)=0.
\end{equation*}
The group equations use disjoint pairs. Writing $-Y=(1-Y)-1$ for the
second indicator gives a translated sum of independent bits of variance
at least $d|B|/n\Ge d^{7/8}/(8r)\Ge d^{1/4}$. Each equation holds with
probability $O(d^{-1/8})$ by Lemma~\ref{lem:tails}. Multiply for $r$
groups, add the smaller exceptional probability and sum over $x,y$.
\end{proof}

The rounds cost $O(n+m)$ by Lemma~\ref{lem:lists}. If they separate $G$,
neither graph needs the kernel trial. For $d=\Theta(n)$ the error
absorbs \eqref{eq:worst}. At $p=1/3$ as at $p=1/2$ the expected time
under $\mathcal G(n,p)$ is quadratic in $n$, linear in output size.

\Needspace{16\baselineskip}
\section{Two independent random graphs}\label{sec:independent}

Here $G$ and $H$ are independent samples from $\mathcal G(n,p)$ and we require
only an exact decision. The algorithm must be correct on every pair.
We maximize over the two edge orders for each pair before taking the
expectation over both graphs. There is no supplied degree information.

\begin{proposition}\label{prop:independent}
Suppose $p=\Theta(1/n)$. For unordered edge arrays with random access
and headers giving just the vertex and edge counts, the optimal expected
time is $\Theta(\sqrt n)$. For sequential edge streams with just $n$
in the header and the length revealed only at the end marker, it is
$\Theta(n)$.
\end{proposition}

\begin{proof}
Write $r_j=\Pr(m=j)$ for the edge count of $G$. The binomial point
bound of Lemma~\ref{lem:tails} gives $\max_j r_j=O(1/\sqrt n)$.
The variance is $O(n)$, so an interval of $O(\sqrt n)$ integers carries
probability at least $1/2$. By independence and Cauchy--Schwarz on
that interval,
\begin{equation*}
        \Pr\bigl(m=|E(H)|\bigr)=\sum_j r_j^2=\Theta(1/\sqrt n).
\end{equation*}
Reject unequal header counts. Otherwise use
Theorem~\ref{thm:main}. Given $G$, the counts agree with probability
$r_m$. The extra work is at most $\sup_{H'}T(G,H')$, giving
expected time at most
\begin{equation*}
        O(1)+\max_j r_j\,\mathbb E_{G\sim \mathcal G(n,p)}
                  \biggl[\sup_{H'}T(G,H')\biggr]=O(\sqrt n).
\end{equation*}

By Lemma~\ref{lem:paths}, equality of counts together with at least
$\eta n$ six-vertex path components in $G$ has probability
$\Omega(1/\sqrt n)$, since the probability of too few paths is only
$O(1/n)$. On this event $m\Ge5\eta n$. Suppose fewer than
$\eta n$ edge entries in total have been read. The union of the observed
edge sets extends to a common set of $m$ edges. Fill the unprobed slots
of each array with the missing edges of this set. This gives an
isomorphic pair, so the test cannot reject. It cannot accept either.
If the actual pair is isomorphic, changing an untouched path in $G$
as in Figure~\ref{fig:switch} destroys isomorphism without affecting
the observations. If the pair is already nonisomorphic, acceptance
is incorrect. Thus the test needs at least $\eta n$ probes on this
event, proving the first lower bound.

For sequential streams, both graphs have at least $5\eta n$ edges
with probability tending to one. Before $\eta n$ probes the test sees
neither end marker. Complete the two prefixes to their union, or
add one further unseen edge to just one
completion. Both answers remain possible, proving the linear lower
bound. The single-pass algorithm of Theorem~\ref{thm:main} gives the
upper bound.
\end{proof}

\clearpage
\phantomsection
\addcontentsline{toc}{section}{References}
\bibliographystyle{plainnat}
\bibliography{references}
\end{document}